\documentclass{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\eps}{\varepsilon}
\newcommand{\calI}{\mathcal I}
\newcommand{\calA}{\mathcal A}
\newcommand{\calP}{\mathcal P}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calC}{\mathcal C}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ee}{\mathrm e}
\newcommand{\SW}{S_W}
\newcommand{\SF}{S_F}
\title[Small values of shifted prime-factor maxima]{Small values and large deviations\\ of shifted prime-factor maxima}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{21 December 2026}
\hypersetup{pdftitle={Small Values and Large Deviations of Shifted Prime-Factor Maxima},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
Let $F_\pm(n)$ be the supremum of $\omega(n\pm j)\log\log j/\log j$ over integers $j\ge3$ with $n\pm j>0$, where $\omega$ counts distinct prime factors. Put $L=\log\log X$ and $b=\log L$. In every interval $\mathcal I$ of at least $X^\delta$ integers in $[X,2X]$, for fixed $\delta>0$, a proportion $|\mathcal I|^{-o(1)}$ of centres have both maxima at most $\mathrm e b+o(1)$. We study lower quantiles at fraction $\exp(-(\log X)^a)$ for fixed $0<a<1$. When all primes through $\exp((\log X)^\lambda)$ count, with $0<\lambda\le1-a$, the quantile in either direction or both is
$C(b+\log((\lambda+a)/C))+o(1)$, where $C=1/\log(1+a/\lambda)$. A weighted sieve also gives explicit two-sided bounds for the unrestricted quantile. At the transition $\log m=u\sqrt L$ we integrate a Gaussian tail to compute cutoff quantiles at fraction $\exp(-m)$ to additive error $o(1)$. For $0<u<\sqrt{(\log 2)/\mathrm e}$ we extend the divergence of the unrestricted two-direction quantile gap to this scale. We prove large-deviation estimates for the maxima and for geometrically weighted divisor sums. For the Mersenne certificates of Erd\H{o}s problem 257 we give an unconditional lower boundary, show that proximity to it forces prime tuples, and obtain the sharp logarithmic rate $L^2/4$ above it under a prime-tuple hypothesis. The exact minimum of $F_+$ is $1.3840127410\ldots$, attained only at $1$. A computer-assisted proof gives the sharp starting points $36707$ and $51057$ for the lower bound $7\log\log(30033)/\log(30033)$ in the two directions. Whether $F_+(n)$ tends to infinity, as asked in Erd\H{o}s problem 1203, remains open.
\end{abstract}
\maketitle
\raggedbottom

\section{Results}
\subsection*{Two quantile scales}
Theorem~\ref{profile} treats lower fractions $\exp(-(\log X)^a)$ for fixed $0<a<1$. Theorem~\ref{normalcost} and Corollary~\ref{normalgap} treat the transition where the per-shift fluctuations are Gaussian. In both ranges we distinguish an asymptotic formula with a prime cutoff from bounds with all primes present.

\subsection*{Notation}
Write $\tau$ for the divisor count and $\omega$ for the number of distinct prime divisors. All logarithms are natural. Throughout, $X$ is large, $L=\log\log X$ and $b=\log L$. Fix $\delta\in(0,1]$. We write $\calI$ for an interval of at least $X^\delta$ consecutive integers in $[X,2X]$, and $\Prob_\calI$, $\E_\calI$ refer to $n$ chosen uniformly from $\calI$. In sums or suprema discard terms with $n+\sigma j\le0$. For $\sigma\in\{-1,1\}$, $\beta>1$ and $f\in\{\tau,\omega\}$ set
\[
 F_\sigma(n)=\sup_{j\ge3} w(j)\,\omega(n+\sigma j),\qquad
 W_{\sigma,f}(n)=\sum_{j\ge1}\beta^{-j}f(n+\sigma j),\qquad
 w(t)=\frac{\log\log t}{\log t}.
\]
The two rate functions are
\[
 h(u)=u\log u-u+1\quad(u>0),\quad h(0)=1,\qquad
 I(u)=\begin{cases}h(u)&0\le u\le1,\\0&u>1,\end{cases}
\]
and the lower-tail exponent is
\[
 \Lambda(\theta)=\sum_{j\ge3}I\bigl(\theta/w(j)\bigr)\qquad(\theta>0).
\]
The sum is finite because $w(j)\to0$. Lemma~\ref{wlemma} shows that $w_*=\max_{j\ge3}w(j)$ is attained only at $j=15$, with $w_*=0.367876\ldots$, and that $\Lambda(\theta)>0$ exactly when $\theta<w_*$. Statements with $o(1)$ are uniform in $\calI$.

\subsection*{How small can both maxima be?}
Erd\H{o}s problem 1203 asks whether $F_+(n)\to\infty$. The following upper bound on the minimum holds in every interval under consideration and controls both signs at the same integers.

\begin{theorem}\label{minthm}
Fix $0<\delta\le1$ and $D>0$. For a constant $C_{\delta,D}$ and all sufficiently large $X$,
\[
 \#\left\{n\in\calI:\max(F_+(n),F_-(n))\le
       \ee b+C_{\delta,D}\frac{b^2}{L}\right\}
 \ \ge\ |\calI|\exp\left(-\frac{\log X}{L^D}\right).
\]
\end{theorem}
Here $b^2/L\to0$. Thus the minimum of the larger of the two maxima is at most $\ee\log\log\log X+o(1)$. No optimality of $\ee$ is asserted. The count is at least $|\calI|^{1-o(1)}$ but its guaranteed proportion tends to zero.

In the other direction, Theorem~\ref{floor} determines the absolute minimum of $F_+$ and gives an eventual lower bound for each sign. The former is elementary. The latter uses an $S$-unit equation. Corollary~\ref{last} determines the last exception in each direction.

The main step in Theorem~\ref{minthm} is the simultaneous bound \eqref{envbound} below. With $t=\log j$, it gives a bound of $\ee t+O(\log(2+t))$ until $t=L$ and $t+(\ee-1)L+O(\log(2+t))$ thereafter up to $L^2$. The change at $L$ is essential. A single bound proportional to $\log j$ over all shifts would leave the factor $\log\log j$ unbounded.

\subsection*{How rare are these small values?}
Write $B_X=\log X$. For $G=F_+,F_-$ or $\max(F_+,F_-)$, sort the values $G(n)$, $n\in\calI$, in increasing order, retaining ties. Write $q_G(s)$ for the value at rank $\lceil|\calI|\exp(-\exp s)\rceil$. For example $s=aL$ corresponds to a lower fraction $\exp(-B_X^a)$.

\begin{theorem}[Lower quantiles of the unrestricted maximum]\label{quantiles}
For each of the three choices of $G$, uniformly in $\calI$, the following hold.
\begin{enumerate}
\item[(i)] For fixed $0<a<1$ let $u_a>1$ be the solution of $h(u_a)=a$. Then
\[
 \left(\frac1{-\log(1-a)}-o(1)\right)b
 \ \le\ q_G(aL)\ \le\
 \left(\frac{u_a}{a}+o(1)\right)b .
\]
\item[(ii)] If $s/b\to\infty$ and $s/L\to0$, then
\[
 q_G(s)\sim L\frac{\log s}{s}.
\]
\end{enumerate}
\end{theorem}
In particular, for large $X$,
\begin{equation}\label{examplefour}
 \exp(-B_X^{3/5})\le\Prob_\calI(G\le4b)\le\exp(-B_X^{1/5}).
\end{equation}
Indeed $1/\log(5/4)>4$ and $h(2.4)>3/5$, so the two rank comparisons are strict. Section~\ref{stage} improves both bounds in (i). In particular Theorem~\ref{profile} reduces the upper coefficient strictly for every $a$. Corollary~\ref{invert} converts its cutoff formula into a two-term count on the double logarithmic scale. It also determines the quantile up to $o(1)$ when all primes through $\exp((\log X)^\lambda)$ count, for each fixed $0<\lambda\le1-a$. In (ii) one can take $s=\sqrt L$, giving $q_G(s)\sim\tfrac12\sqrt L\log L$. These ranks tend to infinity. Neither assertion gives a lower bound at rank one.

\paragraph{A finer comparison.}
For $b=o(s)$ and $s=o(\sqrt L)$, Corollary~\ref{difference} separates the one-sign and two-sign quantiles, which have the same leading term in (ii). For example, at $s=L^{1/3}$ the increase is asymptotic to $(\log 2)L^{1/3}\log L/3$. It tends to infinity even though its ratio to the quantile tends to zero. Theorem~\ref{longtail} gives the underlying probability estimate. Its proof uses independent Poisson variables to dominate all the counts simultaneously. This avoids paying for one prescribed count at every shift.

\subsection*{The maximum function}
\begin{theorem}[Large deviations of $F_\sigma$]\label{ldp}
Fix $\delta\in(0,1]$ and $\sigma\in\{-1,1\}$.
\begin{enumerate}
\item[(a)] For fixed $0<\theta<w_*$,
\[
 \Prob_\calI\bigl(F_\sigma(n)\le\theta L\bigr)=(\log X)^{-\Lambda(\theta)+o(1)} .
\]
For fixed $\theta_+,\theta_-\in(0,w_*)$ the two events $F_+(n)\le\theta_+L$ and $F_-(n)\le\theta_-L$ hold together with probability $(\log X)^{-\Lambda(\theta_+)-\Lambda(\theta_-)+o(1)}$.
\item[(b)] For fixed $\theta>w_*$,
\[
 \Prob_\calI\bigl(F_\sigma(n)\ge\theta L\bigr)=(\log X)^{-h(\theta/w_*)+o(1)} .
\]
\item[(c)] For some constant $c>0$, with probability $1-O((\log X)^{-c})$ the unique maximizing shift is $15$ in both directions. Consequently $F_\sigma(n)/L\to w_*$ in probability.
\end{enumerate}
\end{theorem}
The two tails have different mechanisms. A small maximum constrains every shift $j$ with $w(j)>\theta$ at once, and the costs add. A large maximum is produced most cheaply by one integer, $n+15\sigma$, having $(\theta/w_*)L$ prime factors. The dominance in (c) is asymptotic. With $\theta=(w(15)+w(16))/2$ the two exponents in the proof are approximately $4.323\cdot10^{-9}$ and $4.324\cdot10^{-9}$. Thus one may take $c=4\cdot10^{-9}$. Table~\ref{values} lists values computed by the script \texttt{check.py} distributed with this note. For example, the two exponents at lower level $0.3L$ and upper level $L$ are $\Lambda(0.3)\approx1.28604$ and $h(1/w_*)\approx1.000019$, respectively.

These are statements about the limit. The proofs give, for a single sign in part (a) and in Theorem~\ref{deep}, $-O(mL^{4/5}\log L)\le\log\Prob+L\Lambda(\theta)\le O(m\log L)$ with $m=m(\theta)$, so this error estimate guarantees dominance of the main term when $L^{1/5}$ is large compared with $(\log m)^2\log L$. In the independent Poisson model with $\theta=0.3$ the exponent for the active shifts divided by $L$ is $1.90$ at $L=1000$ and $1.45$ at $L=5000$, against the limit $\Lambda(0.3)\approx1.286$. For the upper tail at $\theta=1$ the sum of model upper-tail probabilities for $3\le j<20000$ gives a negative logarithm divided by $L$ of about $1.004$ at $L=1000$.

\begin{table}[ht]
\centering
\begin{tabular}{cccc@{\qquad\qquad}cc}
\toprule
$\theta$&$\{j:w(j)>\theta\}$&$m(\theta)$&$\Lambda(\theta)$&$\theta$&$h(\theta/w_*)$\\
\midrule
$0.36$&$10\le j\le29$&$29.9$&$0.00229$&$0.40$&$0.00371$\\
$0.35$&$8\le j\le47$&$47.3$&$0.0201$&$0.50$&$0.0579$\\
$0.30$&$6\le j\le379$&$379$&$1.286$&$0.75$&$0.4135$\\
$0.25$&$5\le j\le5503$&$5504$&$21.28$&$1.00$&$1.00002$\\
$0.20$&$4\le j\le332105$&$3.32\cdot10^5$&$821.0$&$2.00$&$4.768$\\
\bottomrule
\end{tabular}
\caption{Lower-tail exponent $\Lambda(\theta)$ for $\theta<w_*$ and upper-tail exponent $h(\theta/w_*)$ for $\theta>w_*$. Here $m(\theta)$ is the real solution of $w(m)=\theta$ above $\ee^{\ee}$.}\label{values}
\end{table}

\begin{theorem}[Deep lower tail]\label{deep}
Fix $\delta\in(0,1]$ and $\theta_0<w_*$. Let $S\subseteq\{-1,1\}$ be nonempty and let $\theta_\sigma=\theta_\sigma(X)\in[w(L^{3/2}),\theta_0]$ for $\sigma\in S$. Then
\[
 \Prob_\calI\bigl(F_\sigma(n)\le\theta_\sigma L\ \ (\sigma\in S)\bigr)
 =\exp\Bigl(-(1+o(1))\,L\sum_{\sigma\in S}\Lambda(\theta_\sigma)\Bigr),
\]
where the $o(1)$ depends only on $\delta$, $\theta_0$ and $X$. The upper bound holds also for $n$ uniform in any arithmetic progression with at least $X^\delta$ terms in $[X,2X]$.
\end{theorem}
For $0<\theta<w_*$ let $m(\theta)$ be the unique real $m>\ee^{\ee}$ with $w(m)=\theta$. The size of $\Lambda$ is given by Lemma~\ref{asym}: for $m\ge\ee^{\ee^2}$,
\begin{equation}\label{second}
 \Lambda(w(m))=\Bigl(1-\frac1{\log\log m}\Bigr)^2\frac{m}{(\log m)^2}\Bigl(1+O\Bigl(\frac1{\log m}\Bigr)\Bigr).
\end{equation}
The factor $(1-1/\log\log m)^2$ matters at every computable size. At $m=10^6$ the computed value of $\Lambda(w(m))$ is $0.416$ times $m/(\log m)^2$ and about $1.084$ times the right side of \eqref{second} without its error factor. Since $\log m(\theta)\sim\theta^{-1}\log(1/\theta)$ as $\theta\to0$, the exponent $\Lambda(\theta)$ grows like $\exp((1+o(1))\theta^{-1}\log(1/\theta))$.

\begin{corollary}\label{oldscale}
Fix $a>0$ and put $m=aL(\log L)^2$. Then $\Prob_\calI(F_\sigma(n)\le Lw(m))=\exp(-(a+o(1))L^2)$, with a relative error of order $1/\log\log L$ in the exponent. With $m=ab(\log b)^2$ the probability is $\exp(-(a+o(1))Lb)$.
\end{corollary}
\begin{proof}
Theorem~\ref{deep} and \eqref{second}, since $\log m\sim\log L$ in the first case and $\log m\sim\log b$ in the second.
\end{proof}

\subsection*{Weighted sums}
Let $\gamma=\log\beta/\log2$. The weighted conditions have scale $s_f$, exponent scale $Q_f$ and constant $c_f$ given by
\[
\begin{array}{c|ccc}
 f&s_f&Q_f&c_f\\ \hline
 \tau&L&L^2&(\log 2)/(4\log\beta)\\
 \omega&b&Lb&1/\log\beta
\end{array}
\]
\begin{theorem}[Weighted sums, jointly with maxima]\label{main}
Fix $\delta\in(0,1]$, $\beta>1$, $f\in\{\tau,\omega\}$, $\theta_0<w_*$, a nonempty set $\SW\subseteq\{-1,1\}$ and a set $\SF\subseteq\{-1,1\}$, possibly empty. Let $\theta_\sigma\in[w(L^{3/2}),\theta_0]$ for $\sigma\in\SF$. For every sufficiently large fixed $B$,
\begin{equation}\label{rate}
 \Prob_\calI\bigl(W_{\sigma,f}(n)\le B\ (\sigma\in\SW),\ F_\sigma(n)\le\theta_\sigma L\ (\sigma\in\SF)\bigr)
 =\exp\Bigl(-(1+o(1))\Bigl(|\SW|c_fQ_f+L\sum_{\sigma\in\SF}\Lambda(\theta_\sigma)\Bigr)\Bigr).
\end{equation}
The upper bound holds for every fixed $B>0$, and for $n$ uniform in any arithmetic progression with at least $X^\delta$ terms in $[X,2X]$.
\end{theorem}
At $\beta=2$ and $\SF=\emptyset$ this says that $\sum_{j\ge1}2^{-j}\tau(n+j)\le B$ on a proportion $\exp(-(\frac14+o(1))L^2)$ of integers, and $\sum_{j\ge1}2^{-j}\omega(n+j)\le B$ on a proportion $\exp(-(\frac1{\log2}+o(1))L\log L)$. Formula \eqref{rate} concerns the logarithm of the probability. It gives no relative asymptotic for the count.

\begin{remark}\label{bridge}
Dividing \eqref{rate} by its case $\SF=\emptyset$ shows that, conditionally on the weighted bounds, the maximum bounds have probability $\exp(-(1+o(1))L\sum_{\sigma\in\SF}\Lambda(\theta_\sigma))$ whenever $L\sum_{\sigma\in\SF}\Lambda(\theta_\sigma)\gg Q_f$. The weighted condition acts at shifts of order $s_f$ and the maximum condition at shifts of order $m(\theta_\sigma)$. The two conditions may involve the same integers, and the costs still add (Lemma~\ref{costlemma}).
\end{remark}

\begin{proposition}[A large value near a small weighted sum]\label{spike}
Fix $\beta>1$, $f\in\{\tau,\omega\}$, a nonempty $\SW$, $\alpha>0$ and $B$ sufficiently large. Put
\[
 H_0=\ceil{(\log X)^2},\qquad N=\Bigl\lceil\frac{\alpha Q_f}{\log(Q_f/L)}\Bigr\rceil .
\]
If $|\calI|=X^{1-o(1)}$, then
\[
 \Prob_\calI\left(W_{\sigma,f}(n)\le B\ (\sigma\in\SW),\
 \max_{H_0\le k\le2H_0}\omega(n+k)\ge N\right)
 =\exp(-(|\SW|c_f+\alpha+o(1))Q_f).
\] The same holds for one prescribed $k\in[H_0,2H_0]$ and with $n-k$ in place of $n+k$. On intervals of length at least $X^\delta$ the lower bound still holds, and the upper bound holds with $\delta\alpha$ in place of $\alpha$.
\end{proposition}

\subsection*{Scope and sources}
Problem 1203 of \cite{EP} asks for a proof that $F_+(n)\to\infty$. Problem 679 asks whether, for each $\eps>0$, infinitely many $n$ satisfy $w(k)\omega(n-k)<1+\eps$ for all $k_0(\eps)\le k<n$. Both are pointwise questions at bounded levels. Theorems~\ref{ldp} and~\ref{deep} describe levels $\theta L$ with $\theta\ge w(L^{3/2})$, which tend to infinity, and they do not decide either question. Yu \cite[Theorem 1]{Yu} proves a uniform upper bound for the number of integers with $F_+(n)\le A$ at every fixed $A>1$, on intervals of arbitrary location. His proof uses blocks of shifts, primes above the block length, moment amplification and a transfer by congruences. More precisely, for an interval of length $X$ and fixed $A>1$, his exceptional proportion is at most
\[
 \exp\left(-(\log X)\exp\left(-c (L^{A-1}/b)^{1/A}\right)\right),
 \qquad c>A\ee^{-1/A}(A-1)^{-1+1/A}.
\]
Our lower count in Theorem~\ref{minthm} uses all prime factors, allows a growing level and concerns intervals in $[X,2X]$. It is compatible with Yu's bound. Yu also observes that $F_+(n)>1$ for every $n$. Our comparison concerns work publicly available on 21 December 2026.

Hong \cite{Cutoff} studies the forward test restricted to primes $j<p\le y$, with additional results when all primes $p\le y$ count. Its Poisson approximation concerns the negative logarithm of the failure probability for $1+\eta\le A=o(b)$. The same paper gives a relative count and a conditional Poisson law for newly successful shifts in the restricted test. Its Theorems 11 and 13 treat all primes up to the cutoff, down to the exact minimum and its residue classes. Its Theorem 14 gives an all-prime arrival law with a time change in a smaller parameter range \cite{Cutoff}. Theorem~\ref{quantiles} here concerns unrestricted values. In particular, at the same lower fraction $\exp(-(\log X)^a)$ on $[X,2X)$, \cite[Corollary 2]{Cutoff} puts a suitable truncated quantile at $(1+o(1))T$, $T\to\infty$, $T=o(b)$. We locate the unrestricted quantile between explicit positive multiples of $b$. The common tools are transfer by congruences and the fact that one prime above a block can divide at most one shift in the block. We supply the arguments needed here.

Tao and Ter\"av\"ainen \cite{TT} obtained simultaneous linear bounds for prime-factor counts. Lau \cite[Theorems 1.1 and 1.3]{Lau} obtained $O(\log j)$ bounds even with multiplicity, for infinitely many centres in each direction. We follow their strategy of varying the sieve cutoff with the shift. Here we work with distinct factors. We sieve both directions together, keep the dependence on $X$ in the exponential moment and count centres locally. Section~\ref{newproof} proves Theorem~\ref{minthm} and explains how a one-sided existence bound of order $b$ can already be deduced from intermediate estimates in Lau's proof. The distinctions here are the explicit leading coefficient in an upper bound, the number of centres, the simultaneous signs and the shorter intervals.

The series of problem 69 is $\sum_{k\ge2}2^{-k}\omega(k)=\sum_p(2^p-1)^{-1}$. Its irrationality was proved by Tao and Ter\"av\"ainen \cite{TT}. At $\beta=2$ the sum $W_{+,\omega}(n)$ is the unreduced tail of that series after a shift by $n$. A bound on the tail does not control its fractional part, so Theorem~\ref{main} gives no digit information. 

For the Mersenne certificates of Erd\H{o}s problem 257, Corollary~\ref{mer} improves the coefficient $0.1$ in the exponential upper bound of \cite[Theorem~12]{Hong} to $1/4+o(1)$ throughout the same range of progressions. Under Hypothesis~\ref{hyp} the coefficient $1/4$ is optimal for the count over all integers at every fixed threshold above an explicit boundary. At and below that boundary the set is eventually empty, unconditionally.

\section{Small maxima in every interval}\label{newproof}
We prove Theorem~\ref{minthm} independently of the large-deviation estimates. For the next two lemmas let $K=K(X)$ be any integer with $K\to\infty$ and $KL=o(\log X)$. Set
\[
 P=10K,\qquad Q=\prod_{p\le P}p,\qquad \rho=\delta/20.
\]
Implied constants are independent of $K$. The threshold for $X$ may depend on its rate of growth. We work on multiples of $Q$, so every prime up to $P$ dividing $n\pm j$ divides $j$. At larger primes we sieve both signs. The number of shifts sieved in a band will grow almost as fast as the reciprocal of its logarithmic width.

\begin{lemma}[A set of centres]\label{nearcentres}
Let $K\to\infty$ with $KL=o(\log X)$. There is a set $\mathcal B\subseteq\calI$ of multiples of $Q$ with
\[
 |\mathcal B|\ge|\calI|\exp(-O_{\delta}(KL)).
\]
If $n\in\mathcal B$, $1\le j\le K$ and $p>P$ divides $n\pm j$, then
\begin{equation}\label{cutband}
 p>X^{c/(j(1+\log j)^3)}
\end{equation}
for some $c=c(\delta)>0$. For every integer $h$ and every $d\le X^\rho$ supported on primes above $P$,
\begin{equation}\label{newdiv}
 \Prob_{\mathcal B}(d\mid n+h)\le \frac5d \prod_{p\mid d}(1-2K/p)^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Take $a_i=2^i/(i+1)^3$, $J_i=\min(K,\lfloor a_i\rfloor)$, $i\ge0$. Use bands
\[
 \mathcal D_i=\{p>P:X^{\kappa2^{-i-1}}<p\le X^{\kappa2^{-i}}\}.
\]
Here $\kappa>0$ will be fixed in terms of $\delta$. For each $p\in\mathcal D_i$ forbid the $2J_i$ classes $\pm j\bmod p$ with $1\le j\le J_i$. Let $\mathcal B$ consist of the multiples of $Q$ avoiding all forbidden classes. For $j\le K$ there is an $i_0=O(1+\log j)$ such that $a_i\ge j$ for all $i\ge i_0$ and $2^{i_0}\ll j(1+\log j)^3$. Indeed take the first such index on the increasing branch $i\ge5$, using $a_i\ge 2^{i/2}$ for large $i$ and minimality. The union of those bands gives \eqref{cutband}.

Write $v_p=2J_i/p$ on a band, and zero elsewhere, $V=\prod_p(1-v_p)$. In the independent uniform residue model the number $\nu_i$ of violations in band $i$ has mean $\mu_i\le 2a_i$ by Mertens' estimate (each band has reciprocal mass at most 1 for large $X$). There are $O(L)$ nonempty bands. Thus $V\ge\exp(-2\sum_i\mu_i)\ge\exp(-O(KL))$. For an absolute constant $A$ take
\[
 r_i=2\lceil A(a_i+i+1)\rceil,\quad
 U_i=\sum_{\ell=0}^{r_i}(-1)^\ell\binom{\nu_i}{\ell},\quad
 R_i=\binom{\nu_i}{r_i+1}.
\]
We have $0\le U_i-\mathbf1_{\nu_i=0}\le R_i$ by Bonferroni. Independence gives
\[
 \frac{\E R_i}{\Prob(\nu_i=0)}\le
 \exp(2\mu_i)\left(\frac{\ee\mu_i}{r_i+1}\right)^{r_i+1}.
\]
The sum is below $1/10$ for large fixed $A$, since $\mu_i\le r_i/A$ and $r_i\ge2A(i+1)$. The same holds after any primes are omitted. The upper product $\prod_i U_i$ and the lower expression obtained by subtracting $\sum_i R_i\prod_{s\ne i}U_s$ bound the avoidance indicator by telescoping. Their model expectations are between $0.8V$ and $2V$, since the upper product has expectation between $V$ and $\exp(1/10)V$ and the subtraction costs at most one tenth of this expectation.

Choose $\kappa$ with $\kappa\sum_i(r_i+1)2^{-i}<\rho$. This is possible since $\sum_i(i+1)^{-3}<\infty$. Each expanded expression has squarefree moduli $q\le X^\rho$. A prime subset occurs at most once, since an exceptional band is identified by its size $r_i+1$. It imposes at most $q$ residue classes. On the multiples of $Q$, optionally subject to $n\equiv-h\bmod d$ with the primes of $d$ omitted from the sieve, the Chinese remainder theorem therefore gives the count
\[
 \frac{|\calI|}{Qd}\times\text{(model expectation)}+O(X^{2\rho})
\]
for either expression. The error is negligible even relative to $|\calI|V/(Qd)$, as $\log Q\ll K\log K$, $KL=o(\log X)$ and $3\rho<\delta$. Take $d=1$ for the lower bound $|\mathcal B|\ge|\calI|V/(2Q)$. For the upper bound omission costs at most the product in \eqref{newdiv}. Dividing proves the lemma.
\end{proof}

\begin{lemma}[Simultaneous bounds on the shifts]\label{envelope}
Let $K\to\infty$ with $KL=o(\log X)$, and fix $v>1$. Write $t=\log j$ and set
\[
 (v_j,M_j,E_j)=
 \begin{cases}
 (\ee,t,\log(2+t)),& j\le K,\\
 (v,L,\log(2+L+t)),& j>K.
 \end{cases}
\]
For a sufficiently large fixed $t_0=t_0(\delta,v)$ at least half of $\mathcal B$ from Lemma~\ref{nearcentres} satisfy, simultaneously for both signs and $3\le j\le X/2$,
\begin{equation}\label{envbound}
 \omega(n\pm j)\le
 \begin{cases}
 O_{\delta,t_0}(1), & t<t_0,\\
 (t+(v_j-1)M_j+C E_j)/\log v_j,&t_0\le t\le L^2,\\
 C' t/\log t,&t>L^2 .
 \end{cases}
\end{equation}
Here $C,C'$ depend only on $\delta,v$.
\end{lemma}
\begin{proof}
For bounded $j$ use \eqref{cutband} and $n\pm j\le3X$. Write $D_p=(1-2K/p)^{-1}$ for $p>P$. In any prime sum with those primes the replacement of $1/p$ by $D_p/p$ costs $O(1)$, since $\sum_{p>P}K/p^2\ll1$.

For $t_0\le t\le L^2$ put $r=\lceil 100(t+M_j)\rceil$, $Y=X^{\rho/(2r)}$. We have $Y>P$. At primes in $(P,Y]$ restrict to the possible factors in \eqref{cutband} when $j\le K$, with no further restriction when $j>K$. Call this set $\mathcal R$. Its mass satisfies
\begin{equation}\label{massnew}
 \mu=\sum_{p\in\mathcal R} D_p/p\le M_j+O_{\delta}(E_j).
\end{equation}
Indeed the unrestricted bound is $L+O(1)$, and \eqref{cutband} gives $t+3\log(1+t)+O_\delta(1)$ when $j\le K$. In particular $\mu\le 2(t+M_j)$ once $t_0$ is large.

Let $U$ count factors from $\mathcal R$ and $V'$ those above $Y$, always counting distinct primes of $n\pm j$. Since $Y^r=X^{\rho/2}$, \eqref{newdiv} gives
\[
 \Prob_{\mathcal B}(U\ge r)\le 5\mu^r/r!\le \exp(-3t)
\]
for large enough $t_0$. On $U<r$, write $u=v_j$ and expand $u^U$ as the sum of $(u-1)^{\omega(d)}$ over squarefree divisors $d$ formed from those $U$ factors. All such $d$ are at most $X^{\rho/2}$.

We retain the large factors in the same expectation. At most $8/\rho$ factors exceed $X^{\rho/4}$. Group the distinct factors in $(Y,X^{\rho/4}]$ greedily into products at most $X^{\rho/2}$. Each completed group except possibly the last exceeds $X^{\rho/4}$. Thus there are at most $s=\lceil8/\rho\rceil+1$ groups. Taking the group with most factors gives
\[
 u^{V'}\le u^{8/\rho}
 \sum_{\substack{q\mid n\pm j,\ q\le X^{\rho/2}\\ q\ \mathrm{squarefree},\ p\mid q\Rightarrow p>Y}}
       u^{s\omega(q)},
\]
where the sum includes $q=1$. As $(d,q)=1$ and $dq\le X^\rho$, \eqref{newdiv} applies to their product. Dropping size restrictions after averaging gives
\begin{align*}
 \E_{\mathcal B}\bigl[\mathbf1_{U<r}u^{U+V'}\bigr]
 &\ll_{\delta,v} \prod_{p\in\mathcal R}(1+(u-1)D_p/p)
           \prod_{Y<p\le3X}(1+u^sD_p/p)\\
 &\le \exp\bigl((u-1)M_j+O_{\delta,v}(E_j)\bigr).
\end{align*}
Indeed the mass above $Y$ is $O_\delta(\log(2r))=O_\delta(E_j)$. At most $\omega(j)$ factors are at most $P$. By Markov's inequality the failure probability in the middle range is at most
\[
 \exp(-3t)+u^{\omega(j)}\exp(-t-(C-C_1)E_j).
\]
For either fixed $u\in\{\ee,v\}$, expansion over squarefree divisors gives
\[
 \sum_{j\le x}u^{\omega(j)}
 \le x\prod_{p\le x}(1+(u-1)/p)\ll_u x(\log x)^{u-1}\qquad(x\ge3).
\]
Sum separately for the two choices of $u$ on $\ell\le t<\ell+1$. Since $E_j\ge\log(2+t)$ the cost per block for each choice is $O_{\delta,v}(\ee^{-2\ell}+(2+\ell)^{u-1-C+C_1})$. Choose $C>C_1+\max(v,\ee)+2$, then $t_0$ large enough that the sum for both signs is below $1/4$.

For $t>L^2$, $\omega(j)\le 3t/\log t$ for large $X$, by the factorial lower bound for the product of distinct primes. Put $u=\lceil A' t/\log t\rceil$, $r'=\lfloor\rho u/3\rfloor$. If $u$ factors exceed $P$, the smallest $r'$ of them have product at most $(3X)^{r'/u}\le X^\rho$. By \eqref{newdiv} the probability is at most $5(\ee(L+O(1))/r')^{r'}$. Since $\log(r'/(\ee(L+O(1))))\ge(\log t)/3$ uniformly in this range, a large fixed $A'$ makes this at most $j^{-3}$. Sum over $j$ and both signs and enlarge $C'$ accordingly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{minthm}]
Take $K=\lfloor(\log X)/L^{D+2}\rfloor$ and $v=\ee$. In the middle range of \eqref{envbound} we have $M_j=\min(t,L)+O_D(\log(2+t))$ and $E_j\ll_D\log(2+t)$. Indeed $j>K$ implies $t\ge L-(D+2)\log L+o(1)$. Multiply \eqref{envbound} by $(\log t)/t$. The middle range gives
\[
 \left(1+(\ee-1)\min(1,L/t)\right)\log t+O_{\delta,D}\left(\frac{(\log t)^2}{t}\right).
\]
For $t_0\le t<L/2$ this is at most $\ee\log L$ after increasing $t_0$ (the gap is at least $\ee\log 2$). For $L/2\le t\le L^2$ the error is $O_{\delta,D}(b^2/L)$. The main term increases up to $L$. On $[L,L^2]$ its derivative has the sign of $t-(\ee-1)L(\log t-1)$. As $(\log t-1)/t$ decreases there, the maximum occurs at an endpoint. The values are $\ee\log L$ and $(2+o(1))\log L$. The other two ranges give bounded contributions. For $j>X/2$ use $n\pm j\le5j$ and the same factorial bound whenever the argument is positive. Finally $KL\ll(\log X)/L^{D+1}$ absorbs the loss of half the centres and all fixed constants.
\end{proof}

\subsection*{What follows from Lau's estimates}
For comparison, we give a deduction of $\min_{X\le n\le2X} F_+(n)\ll b$ from Lau's proof. This deduction uses more than the statements of \cite[Theorems 1.1 and 1.3]{Lau}. Use the probability measure constructed in \cite[Sections 5--6]{Lau}, with his parameter $A$ fixed as in the proof of Proposition 5.1. For $3\le j\le\exp(L^2)$ that proposition gives $\omega(n+j)\le C\log j$ simultaneously with probability at least $6/\pi^2$, since the sum of the failure bounds even from $j=2$ is $1-6/\pi^2$. The weighted contribution is at most $2Cb$.

Put $w_0=0.15\log X$. For $2\le j\le X^{1/100}$ and squarefree $d\le X^{1/5}$ supported above $w_0$, \cite[Lemma 6.1, (6.3)]{Lau} gives
\[
 \Prob(d\mid n+j)\ll C_1^{\omega(d)}/d.
\]
Indeed the sets of primes in his nonempty integral factors are disjoint since $w_0$ exceeds his number of sieved shifts. Each prime contributes two factors of the form $1-p^{-z}$ with $\Re z\ge0$. Their product has absolute value at most $4$. The remaining absolute integral is bounded by a constant by Fourier decay, and there are at most $\omega(d)$ nonempty factors.

For $L^2<t=\log j\le(\log X)/100$, primes at most $w_0$ dividing $n+j$ divide $j$ by the support of the measure, so contribute $O(t/\log t)$ factors. If there are $u=\lceil A't/\log t\rceil$ larger factors, the smallest $r=\lfloor u/10\rfloor$ have product at most $(3X)^{1/10}\le X^{1/5}$. Summing the preceding bound gives probability $\ll(\ee C_1(L+1)/r)^r\ll j^{-3}$ for large fixed $A'$, since $\log(r/(\ee C_1(L+1)))\ge(\log t)/3$. These probabilities sum to $o(1)$. For $j>X^{1/100}$ use $n+j\le3j^{100}$ and the factorial bound. Both remaining ranges contribute $O(1)$ to the maximum on the good set. This proves the comparison without a priority claim for the order of magnitude.

\section{Rate functions and the cost of caps}
\begin{lemma}\label{wlemma}
The function $w$ increases on $(\ee,\ee^{\ee}]$ and decreases on $[\ee^{\ee},\infty)$. Among integers $j\ge3$ its maximum is attained only at $j=15$, and $w_*=w(15)=0.367876\ldots<1/\ee$. For $0<\theta<w_*$ the set $\{j\ge3:w(j)>\theta\}$ is a finite interval of integers containing $15$. The function $\Lambda$ is continuous and nonincreasing, positive on $(0,w_*)$ and zero on $[w_*,\infty)$.
\end{lemma}
\begin{proof}
We have $w'(t)=(1-\log\log t)/(t(\log t)^2)$, which changes sign at $t=\ee^{\ee}=15.154\ldots$. Hence the integer maximum is $w(15)$ or $w(16)$, and $w(15)=0.3678768\ldots>w(16)=0.3678084\ldots$. Unimodality gives the interval. Each term $I(\theta/w(j))$ is continuous and nonincreasing in $\theta$, positive for $\theta<w(j)$ and zero for $\theta\ge w(j)$, and finitely many terms are nonzero near any $\theta>0$.
\end{proof}

\begin{lemma}\label{asym}
For real $m\ge\ee^{\ee^2}$ put $\ell=\log m$ and $\lambda=\log\ell$. Then \eqref{second} holds. Moreover, for $\sqrt m<j\le m$,
\begin{equation}\label{vbound}
 0\le1-\frac{w(m)}{w(j)}\le\frac{2\log(m/j)}{\log m}.
\end{equation}
\end{lemma}
\begin{proof}
Terms with $j>m$ vanish. Terms with $j\le\sqrt m$ contribute at most $\sqrt m$. Let $\sqrt m<j\le m$ and $y=\log(m/j)/\ell\in[0,\tfrac12)$. Since $\log j=\ell(1-y)$,
\[
 v_j:=1-\frac{w(m)}{w(j)}=1-\frac{\lambda(1-y)}{\lambda+\log(1-y)}
 =\frac{(\lambda-1)y+\psi(y)}{\lambda+\log(1-y)},\qquad\psi(y)=y+\log(1-y)\in[-y^2,0].
\]
The denominator lies in $[\lambda-\log2,\lambda]$ and $\lambda\ge2$. Hence $v_j=(1-1/\lambda)\,y\,(1+O(y))$ with an absolute constant, and $0\le v_j\le2y$, which is \eqref{vbound}. From $I(1-v)=\sum_{k\ge2}v^k/(k(k-1))$ on $[0,1]$ we get $I(1-v)=\tfrac12v^2(1+O(v))$. Therefore
\[
 I(w(m)/w(j))=\frac{(1-1/\lambda)^2}{2\ell^2}\,x^2\Bigl(1+O\Bigl(\frac{x}{\ell}\Bigr)\Bigr),\qquad x=\log(m/j).
\]
For $k\in\{2,3\}$ the function $j\mapsto(\log(m/j))^k$ decreases, so $\sum_{\sqrt m<j\le m}(\log(m/j))^k=m\int_0^{\ell/2}x^k\ee^{-x}\,dx+O(\ell^k)=k!\,m+O(m\ell^{-2})$. Summation gives $\Lambda(w(m))=(1-1/\lambda)^2m\ell^{-2}(1+O(1/\ell))+O(\sqrt m)$.
\end{proof}

\subsection*{Cap ratios}
In the setting of Theorem~\ref{main}, allowing $\SW=\emptyset$ to cover Theorems~\ref{ldp}(a) and~\ref{deep}, define for $\sigma=\pm1$ and $j\ge1$ the \emph{cap ratio} $u_{\sigma,j}\in[0,1]$ as the minimum of $1$ and each applicable entry below.
\[
\begin{array}{ll}
 \gamma j/L &(\sigma\in\SW,\ f=\tau),\\
 0 \text{ if } j\le b/\log\beta &(\sigma\in\SW,\ f=\omega),\\
 \theta_\sigma/w(j)&(\sigma\in\SF,\ j\ge3).
\end{array}
\]
Put
\[
 M=\Bigl\lceil\max\bigl(C_0s_f\cdot\mathbf 1_{\SW\ne\emptyset},\ 2\max_{\sigma\in\SF}m(\theta_\sigma),\ 32\bigr)\Bigr\rceil,\qquad
 \calC=\sum_{\sigma=\pm1}\sum_{j\le M}I(u_{\sigma,j}),
\]
with the empty maximum equal to zero. The constant $C_0$ depends on $\delta,\beta$ and is fixed in Section~\ref{rest}. Since $m(\theta_\sigma)\le L^{3/2}$ we have $M\le3L^{3/2}$ for large $X$.

\begin{lemma}[Cost]\label{costlemma}
\begin{enumerate}
\item[(i)] $L\,\calC=(1+o(1))\bigl(|\SW|c_fQ_f+L\sum_{\sigma\in\SF}\Lambda(\theta_\sigma)\bigr)$.
\item[(ii)] If $u'_{\sigma,j}\in[0,1]$ and $|u'_{\sigma,j}-u_{\sigma,j}|\le2L^{-1/5}$ for all $\sigma$ and $j\le M$, then $\sum I(u'_{\sigma,j})=(1+o(1))\,\calC$. The same holds after changing $o(\calC)$ of the ratios arbitrarily.
\item[(iii)] $M\log L=o(L\,\calC)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For the entry $\gamma j/L$ alone a Riemann sum and $\int_0^1I(u)\,du=\tfrac14$ give $\sum_jI(\min(1,\gamma j/L))=L/(4\gamma)+O(1)=c_\tau Q_\tau/L+O(1)$. For the zero caps alone the sum is $\floor{b/\log\beta}=c_\omega Q_\omega/L+O(1)$. For the entry $\theta_\sigma/w(j)$ alone the sum is exactly $\Lambda(\theta_\sigma)$, because $M\ge m(\theta_\sigma)$. Now let $\sigma\in\SW\cap\SF$. Write $A$ for the weighted sum, $\Lambda=\Lambda(\theta_\sigma)$ and $J_W$ for $\ceil{L/\gamma}$ or $\floor{b/\log\beta}$, so $A\asymp J_W$. Since $I$ is nonincreasing, the joint sum $\sum_jI(u_{\sigma,j})$ lies between $\max(A,\Lambda)$ and $A+\Lambda$, and
\[
 A+\Lambda-\sum_jI(u_{\sigma,j})\le O_\sigma:=\sum_{3\le j\le J_W}I(\theta_\sigma/w(j))\le\min(\Lambda,J_W).
\]
Fix $\eps>0$. If $\Lambda\le\eps J_W$ or $\Lambda\ge J_W/\eps$ then $O_\sigma\ll\eps(A+\Lambda)$. Otherwise $m=m(\theta_\sigma)\to\infty$ and \eqref{second} gives $m\asymp_\eps J_W(\log J_W)^2$. Then \eqref{vbound} and $I(1-v)\le v^2$ give
\[
 O_\sigma\le\sqrt m+\frac{4}{(\log m)^2}\sum_{j\le J_W}\bigl(\log(m/j)\bigr)^2\ll\sqrt m+J_W\frac{(\log(m/J_W)+2)^2}{(\log m)^2}=o(J_W),
\]
since $\log(m/J_W)\ll_\eps\log\log J_W$. As $\eps$ is arbitrary, $O_\sigma=o(A+\Lambda)$.

(ii) On $[0,1]$ the modulus of continuity of $I$ is $O(v\log(2/v))$. The total change is $O(ML^{-1/5}\log L)$. By (i), \eqref{second}, $\Lambda(\theta_\sigma)\ge\Lambda(\theta_0)>0$ and $m(\theta_\sigma)\le L^{3/2}$ we have $\calC\gg M(\log L)^{-2}$, so the change is $o(\calC)$. Each ratio changes the sum by at most $1$.

(iii) follows from $\calC\gg M(\log L)^{-2}$.
\end{proof}
The integer caps for the lower construction are $La_h$ with ratios $a_h$ within $2L^{-1/5}$ of $u_{\sigma,j}$, except at $o(\calC)$ offsets. By Lemma~\ref{costlemma} all such choices have cost $(1+o(1))L\,\calC$.

\section{The residue model and transfer}\label{transfer}
Let $2\le y\le X$. Let $H$ be a nonempty finite set of integers, called offsets, and $\calP$ a set of primes $p\le y$ such that the elements of $H$ are pairwise incongruent modulo each $p\in\calP$. For an integer $n$ and $p\in\calP$ define the state
\[
 x_p(n)=\begin{cases}(h,1)&p^2\mid n+h,\\(h,0)&p\mid n+h,\ p^2\nmid n+h,\\\varnothing&p\nmid n+h\text{ for all }h\in H.\end{cases}
\]
At most one $h\in H$ occurs, so the state is well defined. In the \emph{model} the states at distinct primes are independent and $x_p$ is the state of a uniform residue class modulo $p^2$. Thus $(h,1)$ has probability $p^{-2}$, $(h,0)$ has probability $p^{-1}-p^{-2}$ and $\varnothing$ has probability $1-|H|/p$.

\begin{lemma}[Transfer with variable truncation]\label{generaltransfer}
At each $p\in\calP$ allow a set $H_p$ of at most $m$ offsets, distinct modulo $p$, in place of $H$, with integer $m\ge1$. Let $\calQ$ be a progression of $N$ integers with common difference coprime to every $p\in\calP$. For every integer $R\ge1$ and sufficiently large $X$ the total variation distance between the state vector for $n$ uniform on $\calQ$ and the independent model is at most
\begin{equation}\label{variabletransfer}
 2(1+3^R)\left(\frac{\ee m(L+1)}R\right)^R+
 \frac{(20my^2)^R}{N}.
\end{equation}
\end{lemma}
\begin{proof}
Put $r=R$. Let $g$ be a function of the state vector with values in $[0,1]$. For a finite $S\subseteq\calP$ and a vector $\mathbf y=(y_p)_{p\in S}$ of nonempty states put
\[
 g_S(\mathbf y)=\sum_{T\subseteq S}(-1)^{|S\setminus T|}g(y_T,\varnothing),
\]
where $(y_T,\varnothing)$ has state $y_p$ at $p\in T$ and $\varnothing$ elsewhere. Then $|g_S|\le2^{|S|}$, and M\"obius inversion on the subsets of the support $\operatorname{supp}(x)=\{p:x_p\ne\varnothing\}$ gives $g(x)=\sum_{S\subseteq\operatorname{supp}(x)}g_S(x_S)$. Let $t(x)=|\operatorname{supp}(x)|$ and let $g^{<r}$ be the same sum restricted to $|S|<r$. If $t<r$ then $g=g^{<r}$. If $t\ge r$ then, by $\binom ti\le\binom tr\binom ri$ for $i\le r\le t$,
\[
 |g-g^{<r}|\le1+\sum_{i<r}\binom ti2^i\le(1+3^r)\binom tr .
\]
Hence under either law $|\E g-\E g^{<r}|\le(1+3^r)\,\E\binom tr$.

\emph{The truncated part.} For $|S|<r$ the event $x_S=\mathbf y$ for specified nonempty states is a union of at most $q_S=\prod_{p\in S}p$ classes modulo $q_S^2$. Each has probability within $1/N$ of its model value by the coprimality assumption. There are at most $\sum_{i<r}(2my)^i\le(2my)^r$ choices of the primes and their states. Thus the difference in truncated expectations is at most $2^r(2my)^ry^r/N$.

\emph{The remainder.} In the model, by Mertens' estimate,
\[
 \E_{\rm model}\binom tr=\sum_{|S|=r}\prod_{p\in S}\frac{|H_p|}{p}
 \le\frac1{r!}\left(m\sum_{p\le y}1/p\right)^r
 \le\left(\frac{\ee m(L+1)}r\right)^r .
\]
On the progression this upper bound increases by at most $(my)^r/N$, since each event of nonempty states on $S$ uses at most $m^r$ classes modulo $q_S$. Adding the two remainder bounds and using $(4my^2)^r+(1+3^r)(my)^r\le(20my^2)^r$ proves \eqref{variabletransfer}.
\end{proof}

For the rest of the paper put $z=X^{1/L^{10}}$.
\begin{corollary}[Transfer at the fixed cutoff]\label{tv}
If $y=z$, $m\le L^{5/2}$ and $N\ge X^{\delta/2}$, then under the hypotheses of Lemma~\ref{generaltransfer} the distance is at most $\exp(-L^3)$ for large $X$.
\end{corollary}
\begin{proof}
Use $R=\lceil L^4\rceil$ in Lemma~\ref{generaltransfer}. The base of the first power in \eqref{variabletransfer} is at most $3L^{-1/2}$ and $R\log(20mz^2)=o(\log X)$. The second term is at most $X^{-\delta/3}$.
\end{proof}

\section{Lower quantiles of the unrestricted maximum}\label{quantproof}
The next argument combines the sieve of Section~\ref{newproof} with the use of a restricted prime range as in \cite{Cutoff}. We give the details since the levels and the estimate needed here are different.

\begin{proof}[Proof of Theorem~\ref{quantiles}, upper bounds]
Apply Lemmas~\ref{nearcentres} and \ref{envelope} with $K=\lfloor\exp(s)/L^3\rfloor$. The hypotheses on $s$ give $K\to\infty$ and $KL=o(\log X)$. The count obtained exceeds the required rank since $KL=o(\exp s)$ and $\exp s=o(\log X)$. For $j\le K$, the weighted maximum is at most $\ee b+O(1)$. For $\log K<t\le L^2$ in \eqref{envbound}, multiplication by $(\log t)/t$ gives the main expression
\[
 \frac{(1+(v-1)L/t)\log t}{\log v}.
\]
Its maximum on $[\log K,L^2]$ is at an endpoint, by the derivative test used in Theorem~\ref{minthm}. The ranges $t>L^2$ and $j>X/2$ contribute $O(1)$ as in Theorem~\ref{minthm}. On $[\log K,L^2]$ the error is $O_{\delta,v}(b\log\log K/\log K)$.

For (i), put $s=aL$ and $v=u_a$. At the left endpoint the coefficient of $b$ tends to $(1+(v-1)/a)/\log v=v/a$. At the right endpoint it tends to $2/\log v\le v/a$ since $a=h(v)\le v-1$ for $1<v\le\ee$. Also $v/a\ge\ee$, because $h(v)/v$ increases up to $v=\ee$. For (ii), $\log K\sim s$ and $L(\log s)/s$ dominates $b$: for $s\le\sqrt L$ use monotonicity, and otherwise use $\log s\ge b/2$. The left endpoint is asymptotic to $(v-1)L(\log s)/(s\log v)$ and all other bounds are lower order. Let the fixed $v$ decrease to one after taking the limit in $X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{quantiles}, lower bound in (i)]
It suffices to bound the probability for one sign. Fix $0<c<1/(-\log(1-a))$ and choose $\lambda<1-a$ close enough to $1-a$ that $\lambda(\exp(1/c)-1)>a$. Put
\[
 d=\lambda\exp(1/c)/c,\quad H=\lfloor B_X^d\rfloor,\quad
 y=\exp(B_X^\lambda),\quad k=\lfloor cb/w(2H)\rfloor+1 .
\]
Use the shifts $H\le j\le2H$ and primes $4H<p\le y$. A shift succeeds when at least $k$ of these primes divide $n+\sigma j$. Any success forces $F_\sigma>cb$. The reciprocal mass $\mu$ is $\lambda L+O(b)$, and $k=(cd+o(1))L$. In the independent residue model let $S$ count successful shifts and $\Lambda_0=\E S$. For one shift the probability of exactly $k$ hits is at least $(1-o(1))\exp(-\mu)\mu^k/k!$: in $k$ independent draws with weights $1/(p\mu)$, a repeat has probability at most $k^2/(4H\mu)=o(1)$, and the odds at $p$ are at least $1/p$. Stirling's formula gives
\[
 \frac{\log\Lambda_0}{L}\ge d-\lambda h(cd/\lambda)+o(1)
 =\lambda(\exp(1/c)-1)+o(1).
\]

We need two inequalities in the model. With $0\le z\le1$,
\[
 \E(1-z)^S\le\exp(-z\Lambda_0),\qquad
 \E\binom Sm\le\Lambda_0^m/m!.
\]
For a single prime, increasing functions of disjoint sets of hit indicators have nonpositive covariance: after subtracting their values at zero the two nonnegative functions have product zero. The property passes to independent unions by conditioning first on one set of primes and then on the others. Changing signs gives the same covariance bound for decreasing functions. Success indicators are increasing functions of disjoint groups of coordinates. Applying the bound successively to the nonnegative factors $1-z\mathbf 1_{\rm success}$ proves the first inequality. Applying it to products of distinct success indicators proves the second.

Choose $\xi>0$ so small that $a+4\xi<\min(1-\lambda,\lambda(\exp(1/c)-1))$. Put
\[
 z=B_X^{a+\xi}/\Lambda_0,\quad
 m=2\lceil B_X^{a+2\xi}/2\rceil,\quad R=\lceil B_X^{a+3\xi}\rceil.
\]
Then $0<z<1$. The even Bonferroni polynomial $\sum_{i=0}^m(-z)^i\binom Si$ majorizes $(1-z)^S$ and hence $\mathbf1_{S=0}$. Its excess over $(1-z)^S$ is at most $z^m\binom Sm$, by the preceding odd truncation (or by independently retaining each success with probability $z$). Its model expectation is therefore at most
\[
 \exp(-B_X^{a+\xi})+\frac{(B_X^{a+\xi})^m}{m!}.
\]
Every product in the polynomial concerns at most $m$ shifts. By \eqref{variabletransfer} its transfer error is at most $\exp(-R)$ for large $X$, since $mL/R=o(1)$ and $R\log(20my^2)=o(B_X)$. The sum of absolute coefficients is at most $(2H+2)^{m+1}=\exp(o(R))$. Thus $\Prob_\calI(F_\sigma\le cb)<\exp(-B_X^a)$ eventually. Let $c$ increase to the asserted constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{quantiles}, lower bound in (ii)]
Fix $0<\epsilon<1$ and $0<\eta<\epsilon/3$. Take $H=\lfloor\exp((1+\eta)s)\rfloor$, $y=X^{1/H^3}$ and primes $4H<p\le y$. For all shifts $H\le j\le2H$, the event $F_\sigma\le(1-\epsilon)L(\log s)/s$ forces at most $(1-\epsilon/2)L$ hits, since $1/w(2H)\sim (1+\eta)s/\log s$. Here $\mu=\sum_{4H<p\le y}1/p=L-O(s+b)\sim L$. In the model each prime hits at most one shift. Writing $N$ for the total hits, we get for fixed $0<z<1$
\[
 \E z^N=\prod_{4H<p\le y}\left(1-\frac{(1-z)(H+1)}p\right)
 \le\exp(-(1-z)(H+1)\mu).
\]
Markov's inequality with $z=1-\epsilon/2$ bounds the probability of the required caps by $\exp(-(h(z)+o(1))(H+1)L)$. Apply \eqref{variabletransfer} with $m=H+1$, $R=\lceil H^2\rceil$. The error is at most $\exp(-R)$ for large $X$, since $H/L\to\infty$, $R\log y=o(\log X)$ and $H^2\log H=(\log X)^{o(1)}$. Both bounds are $o(\exp(-\exp s))$. This proves the remaining assertion by letting $\epsilon$ tend to zero.
\end{proof}

\section{Upper bounds}\label{upper}
\begin{proposition}[Lower-tail bound]\label{chernoff}
Let $\calQ$ be an arithmetic progression of at least $X^\delta$ integers in $[X,2X]$ with common difference $d\ge1$. Let $M\le3L^{3/2}$, $H=\{\sigma j:\sigma=\pm1,\ 1\le j\le M\}$, and let $\calP$ be the set of primes $L^6<p\le z$ with $p\nmid d$. Put $N_h(n)=\#\{p\in\calP:p\mid n+h\}$. For reals $a_h\ge0$ and $t_h=\min(1,a_h/L)$,
\[
 \Prob_\calQ\bigl(N_h(n)\le a_h\ (h\in H)\bigr)\le\exp\Bigl(-L\sum_{h\in H}I(t_h)+24M\log L\Bigr)+\exp(-L^3).
\]
\end{proposition}
\begin{proof}
The offsets are distinct modulo each $p\in\calP$ because $p>L^6>2M$. By Corollary~\ref{tv} it suffices to bound the model probability. Let $\mu=\sum_{p\in\calP}1/p$. Mertens' estimate gives $\sum_{L^6<p\le z}1/p=L-10\log L-\log(6\log L)+o(1)$. The primes dividing $d$ reduce this by at most $\sum_{p\le(\log X)^2}1/p+\omega(d)(\log X)^{-2}\le\log(2L)+2$, since $d\le X$. Hence $L-12\log L\le\mu\le L$. In the model each prime hits at most one offset, so with $0^0=1$,
\[
 \E\prod_{h}t_h^{N_h}=\prod_{p\in\calP}\Bigl(1-\sum_h\frac{1-t_h}{p}\Bigr)\le\exp\Bigl(-\mu\sum_h(1-t_h)\Bigr).
\]
On the event in question $\prod_ht_h^{N_h}\ge\prod_ht_h^{Lt_h}$. Markov's inequality gives the model bound
\[
 \exp\Bigl(-\mu\sum_h(1-t_h)-L\sum_ht_h\log t_h\Bigr)=\exp\Bigl(-L\sum_hI(t_h)+(L-\mu)\sum_h(1-t_h)\Bigr),
\]
and $(L-\mu)\sum_h(1-t_h)\le24M\log L$.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorems~\ref{ldp}(a), \ref{deep} and \ref{main}]
If any required cap is negative the event is empty. Otherwise each condition implies caps on $N_h\le\omega(n+h)$. The condition $F_\sigma(n)\le\theta_\sigma L$ gives $N_{\sigma j}\le\theta_\sigma L/w(j)$ for $j\ge3$. The condition $W_{\sigma,\tau}(n)\le B$ gives $2^{\omega(n+\sigma j)}\le\tau(n+\sigma j)\le B\beta^j$, hence $N_{\sigma j}\le\gamma j+\log B/\log2$. The condition $W_{\sigma,\omega}(n)\le B$ gives $N_{\sigma j}\le B\beta^j\le BL/b^3$ for $j\le(b-3\log b)/\log\beta$. The resulting ratios $t_h$ differ from $u_{\sigma,j}$ by $O(1/L)$ in the first two cases. In the third case they differ by $O(b^{-3})$ at $O(b)$ offsets, and $O(\log b)$ offsets lose the weighted cap. The change in cost is $O(b^{-2}\log b+\log b)=o(\calC)$ by the modulus of continuity of $I$ and $\calC\gg b$. Proposition~\ref{chernoff} and Lemma~\ref{costlemma} give the bound $\exp(-(1+o(1))L\,\calC)+\exp(-L^3)$, and $L\,\calC\ll L^{5/2}$.
\end{proof}

\begin{lemma}[Prime factors outside $(L^6,z{]}$]\label{extreme}
Fix $\eps>0$. Let $N_h(n)$ be the number of primes $L^6<p\le z$ dividing $n+h$. Uniformly for integers $h$ with $|h|\le X/2$,
\[
 \Prob_\calI\bigl(\omega(n+h)-N_h(n)\ge\eps L\bigr)\le\exp\bigl(-\tfrac{\delta}{6}\,\eps L\log L\bigr).
\]
\end{lemma}
\begin{proof}
Let $u=\ceil{\eps L/2}$. If $n+h$ has $u$ prime factors up to $L^6$, their product $d$ is squarefree with $d\le L^{6u}\le|\calI|$, so $\Prob_\calI(d\mid n+h)\le2/d$. Summing over $d$ gives at most $2(\ee S_1/u)^u$ with $S_1=\sum_{p\le L^6}1/p\le\log(6\log L)+1$. If $n+h\le3X$ has $u$ prime factors above $z$, the product $d$ of the smallest $r=\floor{\delta u/2}$ of them is at most $(3X)^{\delta/2}\le|\calI|$. Summing over $d$ gives at most $2(\ee S_2/r)^r$ with $S_2=\sum_{z<p\le 3X}1/p\le10\log L+1$. Both bounds are $\exp(-(1+o(1))\frac{\delta}{4}\eps L\log L)$ or smaller.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ldp}(b)]
Let $\lambda_j=\theta/w(j)$ and $\lambda_*=\theta/w_*>1$, so $\lambda_j\ge\lambda_*$ with equality only at $j=15$.

\emph{Lower bound.} Let $N$ count the primes $L^6<p\le z$ dividing $n+15\sigma$ and $k=\ceil{\lambda_*L}$. With $\mu_0=\sum_{L^6<p\le z}1/p\in[L-12\log L,L]$, the model gives
\[
 \Prob(N=k)=\prod_p\Bigl(1-\frac1p\Bigr)\sum_{|S|=k}\prod_{p\in S}\frac1{p-1}\ge\ee^{-\mu_0-1}\,\frac{\mu_0^k}{2\,k!}=\exp\bigl(-Lh(\lambda_*)-O(\log L)\bigr),
\]
because the terms with a repeated prime in $\mu_0^k$ sum to at most $k^2\mu_0^{k-2}L^{-6}$. Corollary~\ref{tv} with $H=\{15\sigma\}$ transfers this to $\calI$, and $F_\sigma(n)\ge w(15)N$.

\emph{Upper bound.} Fix $0<\eps<(\lambda_*-1)/2$ and split the shifts $j\ge3$.

For $j>X/2$ we have $0<n+\sigma j\le5j$, so $\omega(n+\sigma j)\le(1+o(1))\log j/\log\log j$ and $w(j)\omega(n+\sigma j)\le2<\theta L$.

For $J_1:=\exp(L^{2/5})<j\le X/2$ let $u=\ceil{\lambda_jL}$ and $r=\floor{\delta u/2}$. If $\omega(n+\sigma j)\ge u$, the product of the $r$ smallest prime factors is at most $(3X)^{\delta/2}\le|\calI|$. Hence the probability is at most $2(\ee(L+1)/r)^r$. With $t=\log j\ge L^{2/5}$ we have $r\ge\delta\theta Lt/(3\log t)$ and $\log(r/(\ee(L+1)))\ge\tfrac12\log t$. The probability is at most $2j^{-\delta\theta L/6}$, and the sum over $j>J_1$ is at most $\exp(-\tfrac{\delta\theta}{7}L^{7/5})$ for large $X$.

For $3\le j\le J_1$ let $N_j$ count the primes $L^6<p\le z$ dividing $n+\sigma j$. In the model $\E s^{N_j}\le\exp(\mu_0(s-1))$ for $s\ge1$, so $\Prob(N_j\ge\lambda L)\le\exp(-Lh(\lambda))$ for $\lambda\ge1$. By Corollary~\ref{tv} and Lemma~\ref{extreme},
\[
 \Prob_\calI\bigl(\omega(n+\sigma j)\ge\lambda_jL\bigr)\le\exp\bigl(-Lh(\lambda_j-\eps)\bigr)+\exp(-L^3)+\exp\bigl(-\tfrac\delta6\eps L\log L\bigr).
\]
The last two terms, summed over $j\le J_1$, are at most $\exp(-\tfrac\delta7\eps L\log L)$. Every $j$ has $h(\lambda_j-\eps)\ge h(\lambda_*-\eps)$. Choose $J_0=J_0(\theta)$ with $\lambda_j\ge2\lambda_*$ for $j\ge J_0$. For $J_0\le j\le J_1$ convexity gives
\[
 L\bigl(h(\lambda_j-\eps)-h(\lambda_*-\eps)\bigr)\ge L(\lambda_j-\lambda_*)\log(\lambda_*-\eps)\ge\frac{\theta\log(\lambda_*-\eps)}{2}\cdot\frac{L\log j}{\log\log j}\ge2\log j,
\]
since $\log\log j\le\tfrac25\log L$. Therefore $\sum_{3\le j\le J_1}\exp(-Lh(\lambda_j-\eps))\le(J_0+1)\exp(-Lh(\lambda_*-\eps))$. All other contributions are smaller than any fixed power of $\log X$. Let $\eps\to0$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{ldp}(c)]
Fix $\theta$ strictly between $w(16)$ and $w_*$. The largest weight outside $15$ is $w(16)$, since $w(14)<w(16)$ by direct evaluation. Apply the upper-bound argument of (b) with $15$ omitted and $\lambda_*=\theta/w(16)>1$. This bounds the probability that any of the other shifts reaches $\theta L$ by $(\log X)^{-h(\theta/w(16))+o(1)}$. At shift $15$, Proposition~\ref{chernoff} with only that cap bounds the probability of failing to exceed $\theta L$ by $(\log X)^{-I(\theta/w_*)+o(1)}$. Both exponents are positive. Sum over the signs, and use (a) and (b) for convergence in probability.
\end{proof}

\section{Centres for the lower bound}\label{lower}
Keep the cap ratios $u_{\sigma,j}$ and $M$ of the preceding cap construction. Let $\rho=\delta/200$, $P=10M$ and $H=\{\sigma j:\sigma=\pm1,\ 1\le j\le M\}$.

\emph{Small primes.} Let $q_0=\prod_{p\le P}p^{e_p}$ with $e_p$ least such that $p^{e_p}>L^{10}$. Then $\log q_0=O(M\log L)$. Condition $(\mathrm C_0)$ is $q_0\mid n$. For \emph{every} integer $h$ and every prime $p\le P$,
\[
 p\mid n+h\quad\Longleftrightarrow\quad p\mid h,
\]
since $p\mid n$. For $1\le |h|\le L^4$ we also have $v_p(n+h)=v_p(|h|)$, because $v_p(|h|)<e_p\le v_p(n)$. Only the assertion about multiplicities uses this size restriction.

\emph{Caps.} For $h=\sigma j\in H$ put $k_h=\max(0,\floor{Lu_{\sigma,j}-L^{4/5}})$. If $\sigma\in\SW$ and $j\le J$, where
\[
 J=\begin{cases}\ceil{b^2}&f=\tau,\\ \ceil{(b+3\log b)/\log\beta}&f=\omega,\end{cases}
\]
call $h$ \emph{early} and put $k_h=0$. Condition $(\mathrm C_1)$ requires, for every $h\in H$, at most $k_h$ primes $P<p\le z$ dividing $n+h$, and $p^2\nmid n+h$ for all such primes.

\emph{Bands.} If $\SW\ne\emptyset$, let $\kappa>0$ be a constant depending on $\rho$, chosen in Lemma~\ref{centres}. For $i\ge0$ let $\mathfrak B_i$ be the set of primes $p>z$ with $X^{\kappa2^{-i-1}}<p\le X^{\kappa2^{-i}}$. Condition $(\mathrm C_2)$ requires $p\nmid n+h$ for all $p\in\mathfrak B_i$ and all early $h$ with $|h|\le2^{i/4}$. For $i\ge\ceil{4\log(1+|h|)/\log 2}$ one has $|h|\le2^{i/4}$. These bands cover the portion above $z$ up to $Z_h$ below, and $(\mathrm C_1)$ excludes the primes between $P$ and $z$ at early offsets. Under $(\mathrm C_0)$--$(\mathrm C_2)$ every prime factor above $P$ of $n+h$, for early $h$, exceeds
\[
 Z_h=X^{\kappa2^{-\ceil{4\log(1+|h|)/\log2}}} .
\]

Let $\calA$ be the set of $n\in\calI$ satisfying $(\mathrm C_0)$, $(\mathrm C_1)$, $(\mathrm C_2)$. Let $p_0$ be the model probability of $(\mathrm C_1)$, for the primes $P<p\le z$ and the offsets $H$. Let $v_p$ be the proportion of residues modulo $p$ forbidden by $(\mathrm C_2)$ and $V=\prod_{p>z}(1-v_p)$, with $V=1$ if $\SW=\emptyset$.

\begin{lemma}[Model probability]\label{model}
We have $p_0\ge\exp(-L\sum_{h\in H}I(k_h/L)-O(M\log L))$ and $V\ge\exp(-O(J\log L))$. Consequently $q_0^{-1}p_0V\ge\exp(-(1+o(1))L\,\calC)$.
\end{lemma}
\begin{proof}
Require the empty state at the primes $P<p\le L^6$. Since $2M/p\le\tfrac15$ there, this has probability at least $\exp(-4M\sum_{P<p\le L^6}1/p)=\exp(-O(M\log L))$. At the primes $L^6<p\le z$ require exactly $k_h$ states $(h,0)$ for each $h$ and no state $(h,1)$. With $\mu_0=\sum_{L^6<p\le z}1/p\in[L-12\log L,L]$, the all-empty configuration there has probability $\prod(1-2M/p)\ge\exp(-2ML-1)$. Relative to $\varnothing$, the state $(h,0)$ at $p$ has weight $(1/p-1/p^2)/(1-2M/p)\ge1/p$. Assign distinct primes successively to the $K=\sum_hk_h\le2ML$ labelled places. At each step the available reciprocal mass is at least $\mu_0-K/L^6\ge\mu_0-1$. Dividing by $\prod_hk_h!$ to forget the labels,
\[
 p_0\ge\exp(-2ML-O(M\log L))\prod_{h\in H}\frac{(\mu_0-1)^{k_h}}{k_h!},
\]
and taking logarithms gives a sum over the $2M$ offsets. For $1\le k\le L$, Stirling's formula gives
\[
 -L+k\log(\mu_0-1)-\log(k!)
 =-LI(k/L)+k\log((\mu_0-1)/L)+O(\log L).
\]
The middle term on the right is $O(\log L)$ uniformly and the estimate at zero is exact. In particular $-L+\log((\mu_0-1)^k/k!)\ge-LI(k/L)-O(\log L)$ for $0\le k\le L$. For $V$, each $p\in\mathfrak B_i$ has $v_p\le2\min(J,2^{i/4})/p$, the reciprocals in a band sum to at most $1$, and $O(\log L)$ bands lie above $z$. For the conclusion put $J=0$ when no weighted restrictions occur. Rounding and the subtraction of $L^{4/5}$ change each cap ratio by at most $2L^{-1/5}$ before the early caps are set to zero. In the divisor row this last operation changes $O(b^2)=o(L)$ entries, while $\calC\gg L$. In the prime-factor row the entries up to $\lfloor b/\log\beta\rfloor$ were zero already, so only $O_\beta(\log b)$ further entries change and $\calC\gg b$. Thus Lemma~\ref{costlemma} applies in each case. The logarithms of $q_0$ and $1/V$ are $O((M+J)\log L)=o(L\calC)$, since $J\le M$ for large $X$.
\end{proof}

\begin{lemma}[Centres]\label{centres}
For large $X$,
\begin{align}
 |\calA|&\ge\tfrac12\,|\calI|\,q_0^{-1}p_0V,\label{count}\\
 \Prob_{\calA}(d\mid n+h)&\le\frac{5}{d}\,\Delta(d),\qquad\Delta(d)=\prod_{p\mid d}\Bigl(1-\frac{2M}{p}\Bigr)^{-1},\label{div}
\end{align}
for every integer $h$ and every $d\le X^\rho$ all of whose prime factors exceed $P$. Prime powers in $d$ are allowed.
\end{lemma}
\begin{proof}
\emph{Bands.} Let $\nu_i(n)$ be the number of $p\in\mathfrak B_i$ violating $(\mathrm C_2)$. Put
\[
 t_i=2\ceil{A2^{i/2}},\qquad U_i=\sum_{j=0}^{t_i}(-1)^j\binom{\nu_i}{j},\qquad R_i=\binom{\nu_i}{t_i+1}.
\]
Then $U_i=\binom{\nu_i-1}{t_i}\ge0$ for $\nu_i\ge1$ and $U_i=1$ for $\nu_i=0$, so $\mathbf 1_{\nu_i=0}\le U_i\le\mathbf 1_{\nu_i=0}+R_i$. Telescoping gives
\begin{equation}\label{bonf}
 \prod_iU_i-\sum_iR_i\prod_{\ell\ne i}U_\ell\le\mathbf 1_{(\mathrm C_2)}\le\prod_iU_i .
\end{equation}
In the model the bands are independent, $\mu_i=\E\nu_i\le2\cdot2^{i/4}$, $\E R_i\le\mu_i^{t_i+1}/(t_i+1)!$ and $\Prob(\nu_i=0)\ge\exp(-2\mu_i)$. Since $t_i\ge2A2^{i/2}$ and $\mu_i\le t_i/A$, the ratio is bounded by $\exp(2t_i/A)(\ee/A)^{t_i+1}$. For a sufficiently large absolute $A$ the ratios $\E R_i/\Prob(\nu_i=0)$ sum to less than $\tfrac1{10}$. Write $b_i=\Prob(\nu_i=0)$ and $e_i=\E R_i/b_i$. Independence across bands and $b_i\le\E U_i\le b_i(1+e_i)$ give
\[
 V\le\prod_i\E U_i\le V\exp\left(\sum_i e_i\right),\qquad
 \sum_i\E R_i\prod_{\ell\ne i}\E U_\ell\le
 \left(\sum_i e_i\right)\prod_i\E U_i .
\]
Thus the two model expectations in \eqref{bonf} lie between $0.8V$ and $2V$. Deleting an arbitrary set of primes only decreases the bounds used for $\mu_i$, so the same proof holds with the corresponding modified $V$.

Choose $\kappa$ with $\kappa\sum_i(t_i+1)2^{-i}<\rho$. Expanding the binomial coefficients, each side of \eqref{bonf} is a sum over squarefree $q<X^\rho$ of $\pm$ the indicator that $n$ modulo $q$ lies in the product set $G_q$ of forbidden classes. Each $q$ occurs at most once on each side, since a band with $t_i+1$ primes is uniquely determined by $q$, and $\sum_q|G_q|/q\le2\exp(\sum_{p>z}v_p)=\exp(O(J\log L))$.

\emph{Accumulation of errors.} A direct sum over all residue classes would waste a power of $X$ in the transfer error. Instead, writing $Q'$ for $q_0$ or $q_0d$ below and $p'$ for the applicable model probability, the total for any one class paired with a band modulus $q$ is
\[
 \frac{|\calI|p'}{Q'q}
 +O\left(\frac{|\calI|}{Q'q}\ee^{-L^3}+1\right).
\]
In fact $Q'q\le q_0X^{2\rho}$ and $q_0=X^{o(1)}$, so the progression has at least $X^{\delta/2}$ terms. Once primes in $Q'$ are omitted, its step is invertible at every prime used by the state model. This proves the display by Corollary~\ref{tv}. After division by $|\calI|/Q'$ the sum of the absolute errors is at most a constant times
\[
 \ee^{-L^3}\sum_q |G_q|/q + \frac{Q'}{|\calI|}\sum_q |G_q|
 \ll \ee^{-L^3+O(J\log L)}+X^{-\delta/2},
\]
using $\sum_{q<X^\rho}|G_q|\le X^{2\rho}$ and $3\rho<\delta/2$. This is $o(p_0 V)$ uniformly even when the test modulus $d$ varies.

\emph{Proof of \eqref{count}.} For $q<X^\rho$ and $g\in G_q$ the integers $n\in\calI$ with $q_0\mid n$ and $n\equiv g$ modulo $q$ form a progression of at least $X^{\delta/2}$ terms whose difference $q_0q$ is coprime to the primes in $(P,z]$. Since $p>P>2M$, Corollary~\ref{tv} applies with $|H|=2M\le L^{5/2}$: the number of its terms satisfying $(\mathrm C_1)$ is $(|\calI|/(q_0q)+O(1))(p_0+O(\ee^{-L^3}))$. Summing the left side of \eqref{bonf} over $n$,
\[
 |\calA|\ge\frac{|\calI|}{q_0}\Bigl(0.8\,p_0V-\ee^{-L^3+O(J\log L)}-X^{-\delta/2}\Bigr),
\]
where $X^{2\rho}q_0/|\calI|\le X^{-\delta/2}$ bounds the rounding errors. Lemma~\ref{model} gives $p_0V\ge\exp(-O(L^{5/2}))$, which proves \eqref{count}.

\emph{Proof of \eqref{div}.} Let $\calA_d\supseteq\calA$ be defined by the same conditions with every prime dividing $d$ ignored in $(\mathrm C_1)$ and $(\mathrm C_2)$. The conditions are decreasing in the hits and square flags, so $\calA\cap\{d\mid n+h\}\subseteq\calA_d\cap\{n\equiv-h\ (\mathrm{mod}\ d)\}$. Count the right side with the upper bound in \eqref{bonf}, restricted to $q$ coprime to $d$, on the progressions $q_0\mid n$, $n\equiv-h$ modulo $d$, $n\equiv g$ modulo $q$. These have at least $X^{\delta/2}$ terms and difference coprime to the primes in $(P,z]$ not dividing $d$. With $p_0^{(d)}$, $V^{(d)}$ the model quantities for $\calA_d$ this gives
\[
 \#\{n\in\calA:d\mid n+h\}\le\frac{|\calI|}{q_0d}\Bigl(2\,p_0^{(d)}V^{(d)}+\ee^{-L^3+O(J\log L)}+X^{-\delta/2}\Bigr).
\]
The event $(\mathrm C_1)$ contains its $\calA_d$ version intersected with the empty state at the primes of $d$, so $p_0\ge p_0^{(d)}\prod_{p\mid d,\,p\le z}(1-2M/p)$. Likewise $V\ge V^{(d)}\prod_{p\mid d,\,p>z}(1-2M/p)$ because $v_p\le2M/p$. Hence $p_0^{(d)}V^{(d)}\le\Delta(d)p_0V$, and \eqref{count} gives \eqref{div}.
\end{proof}

\section{Controlling the remaining shifts}\label{rest}
For $y\ge P$ we have $\Delta(p)=1+O(M/p)$ and $\sum_{P<p\le y}\Delta(p)/p\le\log\log y+O(1)$, by comparison with $\sum_{k>P}M/k^2\le\tfrac1{10}$. Constants below may depend on $\rho$ and $\beta$. Let $k_\rho=\ceil{4/\rho}+2$. For both rows in the cap construction take $C_0=2^{k_\rho+1}/\log\beta$, so $M\ge J$ whenever weighted conditions are imposed and $X$ is sufficiently large.

\begin{lemma}\label{moments}
Let $h$ be an integer with $0<n+h\le3X$ on $\calI$.
\begin{enumerate}
\item[(i)] For $Z\ge P$ let $(n+h)_{>Z}$ be the part of $n+h$ composed of primes above $Z$, with multiplicity. Then
\begin{equation}\label{moment}
 \E_{\calA}\,\tau\bigl((n+h)_{>Z}\bigr)\ll_\rho\bigl(1+\log X/\log Z\bigr)^{2^{k_\rho}}.
\end{equation}
\item[(ii)] Let $\calP'$ be a set of primes in $(P,Z]$ and $r\ge1$ with $Z^r\le X^\rho$. The number $Y$ of $p\in\calP'$ dividing $n+h$ satisfies, for integers $u\ge r$,
\begin{equation}\label{fac}
 \Prob_{\calA}(Y\ge u)\le5\,\frac{\bigl(\sum_{p\in\calP'}\Delta(p)/p\bigr)^r}{u(u-1)\cdots(u-r+1)} .
\end{equation}
\item[(iii)] For $Z\ge P$, $u\ge3/\rho$ and $r=\floor{\rho u/3}$,
\begin{equation}\label{far}
 \Prob_{\calA}\bigl(\omega((n+h)_{>Z})\ge u\bigr)\le5\Bigl(\frac{\ee}{r}\sum_{Z<p\le X^\rho}\frac{\Delta(p)}{p}\Bigr)^r .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $v=(n+h)_{>Z}$. At most $4/\rho$ prime factors of $v$, with multiplicity, exceed $X^{\rho/2}$. Group the others greedily into products at most $X^\rho$, each except the last exceeding $X^{\rho/2}$. There are at most $k_\rho$ groups. Write $d_1,\ldots,d_s$ for the groups. Submultiplicativity gives
\[
 \tau(v)\le 2^{4/\rho}\prod_{i=1}^s\tau(d_i)
 \le 2^{4/\rho}\max_{i\le s}\tau(d_i)^{k_\rho}
 \le 2^{4/\rho}\sum_{\substack{d\mid v\\d\le X^\rho}}\tau(d)^{k_\rho},
\]
with empty maximum interpreted as $1$. For $p>Z$ the local sum of the terms of exponent at least two is bounded by
$\Delta(p)p^{-2}\sum_{a\ge2}(a+1)^{k_\rho}2^{2-a}\ll_\rho p^{-2}$. By \eqref{div} the expectation is at most $5\cdot2^{4/\rho}\prod_{Z<p\le X^\rho}(1+2^{k_\rho}\Delta(p)/p+O(p^{-2}))$, and its logarithm is at most
\[
 2^{k_\rho}\sum_{Z<p\le X^\rho}1/p+
 O_\rho\left(1+\sum_{p>P}M/p^2\right)
 \le 2^{k_\rho}\log(1+\log X/\log Z)+O_\rho(1)
\]
by Mertens' estimate. The empty product causes no difficulty if $Z>X^\rho$.

(ii) If $Y\ge u$ there are at least $u(u-1)\cdots(u-r+1)$ ordered $r$-tuples of distinct primes of $\calP'$ dividing $n+h$. By \eqref{div} their expected number is at most $5(\sum\Delta(p)/p)^r$.

(iii) If $u$ primes above $Z$ divide $n+h\le3X$, the product of the smallest $r$ is at most $(3X)^{r/u}\le X^\rho$. Sum \eqref{div} over unordered products.
\end{proof}

\subsection*{Weighted sums}
Let $\sigma\in\SW$. We bound $\E_\calA\sum_{j\ge1}\beta^{-j}f(n+\sigma j)$.

\emph{Early offsets.} For early $h$ the part of $n+h$ up to $P$ divides $|h|$ and the rest is $(n+h)_{>Z_h}$. By \eqref{moment} with $Z=Z_h$ and $\log X/\log Z_h\le 2(1+|h|)^4/\kappa$, we get
\[
 \E_{\calA}\tau(n+h)\ll_{\rho,\kappa}(1+|h|)^{1+4\cdot2^{k_\rho}}.
\]
This also bounds the mean of $\omega(n+h)$ since $\omega(m)\le\tau(m)$. The weighted sum over early offsets has bounded expectation, and its part beyond any fixed $J_0$ tends to zero uniformly as $J_0\to\infty$.

\emph{Row $\tau$, $J<|h|\le M$.} The part of $n+h$ from primes in $(P,z]$ is squarefree with at most $k_h$ prime factors, so its divisor count is at most $2^{k_h}$, and $\beta^{-|h|}2^{k_h}\le\max(\beta^{-J},2^{-L^{4/5}})$. The part up to $P$ divides $|h|$ and has at most $M$ divisors. By \eqref{moment} at $Z=z$ the part above $z$ has expected divisor count at most a fixed power of $L$. Since $\beta^{-J}=L^{-(\log\beta)\log L(1+o(1))}$, the expected sum over this range is $o(1)$.

\emph{Row $\tau$, $M<|h|\le L^4$.} By \eqref{moment} at $Z=P$ the expectation of $\tau(n+h)$ is $\ll(1+|h|)\exp(2^{k_\rho}L)$. Thus $M\ge C_0L$ and the expected sum in this range is
$\ll_\beta(1+M)\exp(2^{k_\rho}L-M\log\beta)=o(1)$.

\emph{Row $\omega$, $J<|h|\le L^4$.} The primes up to $P$ dividing $n+h$ divide $h$, so their number is at most $\log(2+|h|)/\log2$. At most $2/\rho$ primes exceed $X^\rho$. Summing \eqref{div} over primes $P<p\le X^\rho$ gives $\E_\calA\,\omega(n+h)\ll L+\log(2+|h|)$. Since $L\beta^{-J}\le b^{-3}$ the weighted sum is $o(1)$.

\emph{Remote offsets.} For $L^4<|h|\le X/2$ apply the grouping argument of \eqref{moment} on $\calI$ itself, with $\Prob_\calI(d\mid n+h)\le2/d$ for $d\le X^\rho$. This gives $\E_\calI\tau(n+h)\le\exp(O(L))$. By \eqref{count} and Lemma~\ref{model}, passing to $\calA$ costs a factor $\exp(O(L^{5/2}))$, which $\beta^{-L^4}$ absorbs. For $|h|>X/2$ use $f(n+h)\le5|h|$.

Summing over the at most two signs gives $\E_{\calA}\sum_{\sigma\in\SW}W_{\sigma,f}\le C_{\delta,\beta}$ for large $X$. If any weighted bound fails, the sum exceeds $B$. Markov's inequality therefore excludes at most half the centres when $B\ge2C_{\delta,\beta}$.

\subsection*{Maxima}
Let $\sigma\in\SF$, $\theta=\theta_\sigma$, $m=m(\theta)$ and $T=\theta L$. We show that $\omega(n+\sigma j)\le T/w(j)$ for all $j\ge3$ outside a proportion $o(1)$ of $\calA$. Note $T\ge Lw(L^{3/2})\ge L/\log L$ for large $X$, and $T/w(j)\ge\ee T$ for all $j\ge3$.

\emph{Shifts $3\le j\le J_1=\exp(L^{2/5})$, primes above $z$.} By \eqref{far} at $Z=z$ with $u=\ceil{L^{3/4}}$, where the reciprocal sum is $O(\log L)$, the probability that $u$ primes above $z$ divide $n+\sigma j$ is $\exp(-\Omega_\rho(L^{3/4}\log L))$. The union over $j\le J_1$ has probability $o(1)$.

\emph{Shifts $3\le j\le M$.} The primes up to $P$ dividing $n+\sigma j$ divide $j$, so there are $O(\log L)$ of them. On $\calA$ the primes in $(P,z]$ number at most $k_h\le\max(0,Lu_{\sigma,j}-L^{4/5})$. With the previous step the total is at most $Lu_{\sigma,j}\le T/w(j)$ if $Lu_{\sigma,j}\ge L^{4/5}$, and at most $2L^{3/4}\le T/w(j)$ otherwise. 

\emph{Shifts $M<j\le J_1$.} Since $j\ge2m$ and $m\ge m(\theta_0)>\ee^{\ee}$, we have $T/w(j)\ge Lw(m)/w(2m)\ge L(1+c_2/\log m)$ with $c_2=c_2(\theta_0)>0$, and $L/\log m\ge L^{9/10}$. For the uniform constant, the function $(w(m)/w(2m)-1)\log m$ is positive and continuous on $[m(\theta_0),\infty)$ and tends to $\log 2$ by direct expansion. Apply \eqref{fac} to the primes in $(P,z]$ with $r=\floor{L^{4/5}/3}$ and $u=\ceil{L+L^{4/5}}$. The product in the denominator of \eqref{fac} is at least $(L+\tfrac23 L^{4/5})^r$ and $z^r\le X^\rho$. The probability is therefore bounded by
\[
 5\left(\frac{L+O(1)}{L+\tfrac23 L^{4/5}}\right)^r
 =\exp\left(-(\tfrac29+o(1))L^{3/5}\right).
\]
Multiplication by $J_1=\exp(L^{2/5})$ still gives $o(1)$. Here we count distinct primes, so the equivalence from $(\mathrm C_0)$ applies even for $j>L^4$. Every prime up to $P$ dividing $n+\sigma j$ divides $j$. Hence there are at most $\log j/\log2\le2L^{2/5}$ such factors. Together the three prime ranges give $\omega(n+\sigma j)\le L+3L^{4/5}\le T/w(j)$.

\emph{Shifts $J_1<j\le X/2$.} The primes up to $P$ dividing $n+\sigma j$ divide $j$, and $\omega(j)\le T/(2w(j))$ because $\omega(j)\ll1/w(j)$ and $T\to\infty$. Apply \eqref{far} at $Z=P$ with $u=\ceil{T/(2w(j))}$, so that $r\ge\rho Tt/(7\log t)$ with $t=\log j\ge L^{2/5}$. The reciprocal sum in \eqref{far} is at most $L+O(1)$ and $L/T\le\log L$. Hence
\[
 \log\frac{r}{\ee(L+O(1))}\ge\log t-\log\log t-\log\log L-O_\rho(1)\ge\tfrac12\log t ,
\]
and the probability is at most $5\exp(-\tfrac12r\log t)\le5j^{-\rho T/14}\le j^{-3}$. The sum over $j>J_1$ is $o(1)$.

\emph{Shifts $j>X/2$.} Here $0<n+\sigma j\le5j$, so $w(j)\omega(n+\sigma j)\le2\le T$.

\subsection*{Completion}
By the two subsections, at least $\tfrac13|\calA|$ integers $n\in\calI$ satisfy all conditions of Theorem~\ref{main}. With \eqref{count} and Lemma~\ref{model} this proves the lower bound in Theorem~\ref{main}. The case $\SW=\emptyset$ gives the lower bounds in Theorems~\ref{ldp}(a) and~\ref{deep}. \qed

\section{Proof of Proposition~\ref{spike}}
\emph{Upper bound.} Fix $0<\lambda<1$ below the exponent of the interval length and put $u=\floor{\lambda N}$. If $\omega(n+k)\ge N$, the product $d$ of the smallest $u$ prime divisors of $n+k$ is at most $(3X)^\lambda$. Write $Y=|\calI|$. The progression $d\mid n+k$ has $Y/d+O(1)=(1+o(1))Y/d$ terms in $\calI$, uniformly in $d$, since $Y/(3X)^\lambda$ exceeds a fixed positive power of $X$. Proposition~\ref{chernoff} is uniform in the common difference, so the upper bound of Theorem~\ref{main} applies on each progression with the same $o(1)$. The cost of summing these progression proportions, apart from the uniform $1+o(1)$ factor, is at most
\[
 \frac{(L+O(1))^u}{u!}=\exp\bigl(-(\lambda\alpha+o(1))Q_f\bigr),
\]
because $\log(N/L)\sim\log(Q_f/L)$ and $N=o(Q_f)$. The union over $O(H_0)$ shifts costs $\exp(O(L))=\exp(o(Q_f))$ for either row. Thus the resulting upper bound is $\exp(-(|\SW|c_f+\lambda\alpha+o(1))Q_f)$. Let $\lambda$ increase to $1$, or to $\delta$ on intervals of length $X^\delta$.

\emph{Lower bound.} Fix $k\in[H_0,2H_0]$. Add to $(\mathrm C_1)$ the requirement of exactly $N$ hits at the offset $k$ from primes $4H_0<p\le z$, none of them squared. These primes see distinct residues at $k$ and at the offsets in $H$. In the model count take all labelled places from primes $4H_0<p\le z$ and demand the empty state at the primes in $(P,4H_0]$. The reciprocal mass lost is $O(\log L)$, so this demand costs $\exp(-O(M\log L))$. The empty-state factor for the new offset costs $\exp(-O(L))$. There are at most $2ML+N$ labelled places in all. When one is filled, the loss of reciprocal mass to primes already used is at most $(2ML+N)/(4H_0)=o(1)$. Thus the lower estimate in Lemma~\ref{model} retains the factor $\exp(-(|\SW|c_f+o(1))Q_f)$ for the old offsets, and the $N$ new places, after forgetting their order, supply a further factor at least
\[
 \frac{(L-O(\log L))^N}{N!}=\exp\bigl(-(\alpha+o(1))Q_f\bigr).
\]
Here we used Stirling's formula and $N\log(N/L)\sim\alpha Q_f$. This last comparison alone can converge slowly. Writing $R=Q_f/L$ and retaining the ceiling in $N$ gives
\[
 \frac{N\log(N/L)}{\alpha Q_f}
 =1-\frac{\log\log R-\log\alpha}{\log R}
  +O_\alpha\left(\frac{\log R}{Q_f}\right).
\]
In the $\omega$ row $R=b$, whereas in the $\tau$ row $R=L$.

For the transfer, use $H$ below $4H_0$ and $H\cup\{k\}$ above it. Corollary~\ref{tv} allows this variation since each prime has at most $2M+1$ distinct residues. The new event is not decreasing, so \eqref{div} needs an argument. It is needed only for $|h|\le L^4$. If $p>4H_0$ divides $d$ and $d\mid n+h$, then $p\nmid n+k$ because $0<|k-h|<p$. Erasing the states at such primes therefore preserves the count at $k$ and can only help the caps. Primes up to $4H_0$ do not enter the new requirement. Conversely, in the independent model the event with the primes of $d$ omitted, intersected with the condition that each omitted state is empty, implies the original event. Thus restoring these states costs at most the factor $\prod_{p\mid d}(1-(2M+1)/p)^{-1}$ in the upper bound of \eqref{div}. The distinction between deletion on the tested progression and restoration in the model is essential for an exact count. The weighted estimates of Section~\ref{rest} then apply, since the model probability is still $\exp(-O(L^{5/2}))$. The argument at $-k$ is identical. \qed

\begin{remark}
For $f=\tau$, $\beta=2$ and $k=H_0$ the spike gives $F_+(n)\ge(\alpha/2+o(1))L$. A forward maximum far above its normal size $w_*L$ can therefore coexist with a bounded binary divisor sum at the same centre, at the stated additional cost.
\end{remark}

\section{An application to reciprocal Mersenne subsums}\label{application}
The unconditional part uses only the upper bound of Theorem~\ref{main}. For the matching lower bound we state a separate hypothesis. Fix an integer $J_0\ge4$ and put $m_1=\operatorname{lcm}(1,\ldots,P_0)$ for an integer $P_0>\max(10(J_0+1),J_0^2)$. Consider the forms $1+(m_1/j)t$, $1\le j\le J_0$. For $p\le P_0$ we have $p^{v_p(j)+1}\le P_0$: this is immediate if $p\nmid j$, and otherwise $p^{v_p(j)+1}\le j^2$. Thus $p\mid m_1/j$. Larger primes see the distinct roots $-j/m_1\bmod p$. This proves admissibility.

\begin{hypothesis}[Distribution of fixed prime tuples]\label{hyp}
There is a fixed $\vartheta>0$ such that for each such fixed tuple at least $\gg T/(\log T)^{J_0}$ integers $t\in[T,2T]$ make every form prime. With uniform measure on these integers, for each $d\le T^\vartheta$ every allowed residue class has probability
\[
 \frac{1+O(T^{-\eta})}{\#\{\text{allowed classes modulo }d\}}
\]
for some $\eta>0$ which may depend on the tuple. A class is allowed when the product of the forms is coprime to $d$.
\end{hypothesis}

\emph{From uniform Hardy--Littlewood to Hypothesis~\ref{hyp}.}
Assume the uniform Hardy--Littlewood conjecture (UHL) of \cite[\S1]{Hong} for every fixed tuple size at one fixed $0<\delta_0<1$. It allows coefficients up to $V^{\delta_0}$ on any interval in $[V,2V]$, with error $O(V^{1-\kappa})$ for some $\kappa>0$ depending on the size and $\delta_0$. For an allowed class write $t=du+a$, $0\le a<d$, and take $V=T/d$. The transformed forms are pairwise nonproportional and their coefficients are $O_{m_1}(d)$. Uniformly for $d\le T^\vartheta$,
\[
 \frac{d}{V^{\delta_0}}\le T^{(1+\delta_0)\vartheta-\delta_0}=o(1)
 \qquad\left(0<\vartheta<\frac{\delta_0}{1+\delta_0}\right).
\]
Replacing the transformed interval by $[V,2V]$ changes the count by at most two. At primes dividing $d$ the roots disappear, and at all other primes the root counts are unchanged. Thus the ratio of the singular series is $\prod_{p\mid d}(1-\nu_p/p)^{-1}$, where $\nu_p$ counts the original roots. The integral changes by $1/d$ up to an additive $O(1)$ after the endpoint adjustment. The resulting main term is the unrestricted main term divided by $d\prod_{p\mid d}(1-\nu_p/p)$. The unrestricted main term is $\asymp T/(\log T)^{J_0}$ by admissibility. The relative error in each class is therefore $O(T^{-\kappa(1-\vartheta)}(\log T)^{J_0})$ after decreasing $\kappa$ below one. This proves Hypothesis~\ref{hyp} by the argument of \cite[proof of Theorem~15]{Hong}. We use individual classes here. The averaged assumptions of that paper concern sums of errors over moduli and we do not infer this hypothesis from them.

For a fixed integer $m\ge1$ write
\[
 C_m(n)=\sum_{j\ge1}2^{-j}\#\{d\mid n+j:m<d<n+j\},\qquad
 T_m=\sum_{d>m}\frac1{2^d-1},\qquad A_m=T_1+T_m.
\]
The quantity $A_m$ occurs as a bound for the initial contribution of a prime tuple in \cite{Hong}. It is also the exact boundary for the following conditional count.

\begin{corollary}[Mersenne certificates]\label{mer}
Fix $m\ge1$, $B>0$, $c>1$ and $0<\theta<1$. Uniformly for $d\le X^\theta$ and every residue $v\bmod d$,
\[
 \#\{X\le n\le cX:n\equiv v\pmod d,\ C_m(n)\le B\}
 \le \frac Xd\exp\bigl(-(\tfrac14+o(1))L^2\bigr).
\]
If $B\le A_m$ this count is zero for all sufficiently large $X$. Both assertions are unconditional.

Assume Hypothesis~\ref{hyp}. For every fixed $B>A_m$ and every fixed positive integer $r$,
\[
 \#\{X<n\le2X:r\mid n,\ C_m(n)< B\}
 =X\exp\bigl(-(\tfrac14+o(1))L^2\bigr).
\]
In particular $\liminf_{n\to\infty}C_m(n)=A_m$. Since $A_4=0.67053\ldots<3/4$, the same logarithmic asymptotic holds both for $12\mid n$, $C_4(n)<3/4$ and for the unrestricted count with $C_4(n)\le1$.
\end{corollary}
\begin{proof}
\emph{The uniform upper bound.}
At $\beta=2$ we have $W_{+,\tau}(n)\le C_m(n)+m+1$. Apply Theorem~\ref{main} at threshold $B+m+1$ on the progression. For general $c$, partition $[X,cX]$ into a fixed number of intervals of equal length at most $X$, each contained in the dyadic interval starting at its left endpoint. Each progression piece has $\gg_c X^{1-\theta}$ terms, so we may take $\delta=(1-\theta)/2$. The change of scale and fixed factors are absorbed in $o(1)$.

\emph{The boundary.}
Take $R=\floor{\sqrt n}>m$. At each offset $j$ count the divisors $m<d\le R$ of $n+j$ and also the complementary divisors $(n+j)/d$ for $2\le d\le R$ dividing $n+j$. The latter exceed $R$ and are proper. If $u_d\in[1,d]$ is the first positive offset with $d\mid n+u_d$, each such index contributes
\[
 \sum_{j\ge1,\ d\mid n+j}2^{-j}=\frac{2^{d-u_d}}{2^d-1}\ge\frac1{2^d-1}.
\]
Consequently $C_m(n)\ge A_m-2T_R$. If $2\le d\le R$ fails to divide $n$, the complementary contribution alone gives an extra $1/(2^d-1)$. For large $R$ at least one of the three consecutive integers starting at $\floor{R/3}$ fails to divide $n$, since their least common multiple is at least half their product and exceeds $n$. This gives an extra term greater than $2^{-R/2}$, whereas $2T_R\le4\cdot2^{-R}$. Thus $C_m(n)>A_m$ eventually, including the strict inequality needed at the boundary.

\emph{The conditional count.}
For the lower bound, use the construction of Sections~\ref{lower} and \ref{rest} with $\beta=2$, $f=\tau$, $\SW=\{+\}$, $\SF=\emptyset$, $\rho<\min(1,\vartheta)/100$ and the corresponding $C_0$. Put $\eps=B-A_m>0$. Fix $J_0$ large in terms of $\rho,\eps$, and then take $P_0$ as above with $P_0\ge r$, so $r\mid m_1$. Take $n=m_1 t$ and $T=X/m_1$, choosing $t$ uniformly from the prime tuples in Hypothesis~\ref{hyp}. Changing an endpoint costs $O(1)$ integers.

Impose $(\mathrm C_0)$ and omit the fixed positive offsets $j\le J_0$ from $(\mathrm C_1)$ and $(\mathrm C_2)$. In the model, at each prime power $p^a$ choose a uniform class for $t$ among the lifts of allowed residues modulo $p$, independently across primes. The event $q_0\mid m_1t$ is the single zero class modulo $q_0/(q_0,m_1)$. This class is allowed, so its model probability is at least $1/q_0$. Its probability is denoted by $b_0$. For $p>P$ we have $p>P_0$ for large $X$. Among the $p-J_0$ allowed residues, each remaining offset has one distinct root for $n+h$, and the conditional square probability at a hit is $1/p$. Thus its hit probability is $1/(p-J_0)$. The model lower bound of Lemma~\ref{model} changes by $o(L^2)$ in the logarithm. Deleting $J_0$ offsets changes the cost sum multiplied by $L$ by at most $J_0L$. For $s_p=2M-J_0$ remaining offsets the empty probability is $(p-2M)/(p-J_0)$. Relative to the ordinary model on these same $s_p$ offsets, its logarithm changes by $O(MJ_0/p^2)$ at each prime. The weight of a nonsquare hit relative to the empty state is $(1-1/p)/(p-2M)\ge1/p$. The estimates for the bands remain uniform once $P>2J_0$, enlarging the absolute constant in $t_i$ if needed.

For clarity, let $B^-,B^+$ be the lower and upper expressions in \eqref{bonf}, let $g$ indicate $(\mathrm C_1)$ and put $G=g^{<R}$, $D_R=(1+3^R)\binom{t(x)}R$ as in Lemma~\ref{generaltransfer}, with $R=\lceil L^4\rceil$. Since $B^+\ge0$ and $|B^-|\le B^++(B^+-B^-)$, we have
\[
 B^-G-(2B^+-B^-)D_R
 \ \le\ \mathbf1_{(\mathrm C_2)}g\ \le\ B^+(G+D_R).
\]
This controls the sign of the lower polynomial. In the model the band and state factors are independent and $\E(2B^+-B^-)=O(V)$. When testing $d\mid n+h$ for $d\le X^\rho$ supported above $P$, omit primes of $d$ from the sieve as in Lemma~\ref{centres}. Each term involves classes for $t$ to modulus at most $q_0dX^\rho z^{2\lceil L^4\rceil}<T^\vartheta$. Forbidden classes do not occur, since all fixed prime values exceed this modulus (decrease $\vartheta$ below one). On unions of allowed classes the error is $O(T^{-\eta})$ times their model mass. The sum of absolute model contributions is at most
\[
 b_0\,\exp(O(ML+J\log L))
\]
without a divisibility test. Indeed the band expansion costs $O(\prod(1+v_p))$, and the state expansion costs at most $\prod_{P<p\le z}(1+4M/(p-J_0))$, using $2^{|S|}$ for each coefficient. The remainder majorant contributes at most $\exp(-L^3)$ before the band factor by the factorial moment argument of Lemma~\ref{generaltransfer}. With a divisibility test the same bounds acquire a factor at most $d^{-1}\prod_{p\mid d}(1-J_0/p)^{-1}$, by independence. Hence the power saving absorbs all these losses even relative to $b_0p_0 V$ or $b_0p_0V/d$, where $p_0,V$ denote the modified probabilities. In comparing the omitted primes with the full sieve, their $J_0$ forbidden classes and at most $2M-J_0$ further sieve classes together exclude at most $2M$ residues. More explicitly, if $p^a\parallel d$ then a prescribed test class is either forbidden or has mass $p^{-a}(1-J_0/p)^{-1}$. Restoring an empty sieve state costs at most $(1-(2M-J_0)/(p-J_0))^{-1}$ at that prime. The product is at most $p^{-a}(1-2M/p)^{-1}$. This gives \eqref{div} with the same $\Delta(d)$ and the lower bound $\tfrac12 b_0p_0V$ for the conditional proportion of centres.

The early-offset expectation bound of Section~\ref{rest} beyond $J_0$ is a fixed polynomial in $1+j$ independent of $J_0$ once $X$ is large. For the remote offsets the extra loss $O_{J_0,m_1}((\log X)^{J_0})$ is absorbed by $2^{-L^4}$. The intermediate ranges are $o(1)$ as in Section~\ref{rest}. Choose $J_0$ so the mean of the weighted tail beyond it is below $\eps/2$ for large $X$. At least half the centres have tail below $\eps$. For $j\le J_0$, $n+j$ is $j$ times a prime exceeding $j$ and $m$. Hence the initial contribution to $C_m$ is bounded by
\[
 \sum_{j\ge1}2^{-j}\bigl(\tau(j)-1+\#\{d\mid j:d>m\}\bigr)=T_1+T_m=A_m.
\]
Thus the retained centres satisfy $r\mid n$ and $C_m(n)<B$. The initial tuple count costs only $O_{J_0,m_1}(L)$ in the logarithm. Since $\log q_0=O(L\log L)$ and $p_0V\ge\exp(-(\tfrac14+o(1))L^2)$ by the modified model estimate, the retained count is at least
$X\exp(-(\tfrac14+o(1))L^2)$. The uniform bound with $d=r$ supplies the reverse estimate. The decimal for $A_4$ follows by summing through $d=24$ and using $T_{24}\le2^{-24}/(1-2^{-25})$.
\end{proof}

\emph{What proximity to the boundary forces.}
For integers $H\ge1$ and $n>(H+m+4)^3$ we have
\[
 C_m(n)\le A_m+2^{-H-2}
 \quad\Longrightarrow\quad
 j\mid n\ \text{and}\ 1+n/j\ \text{is prime for every }1\le j\le H.
\]
Indeed $R\ge H+5$, so $2T_R\le2^{-H-3}$. The excess for a missing divisor in the boundary argument forces every $j\le H$ to divide $n$. If $q=(n+j)/j$ were composite, take its least prime factor $p$. Then $q/p\ge\sqrt q>\max(m,H)$ is a proper divisor of $n+j$ and its partner $jp$ also exceeds $j$. If both exceed $R$, the divisor $q/p$ contributes an uncounted $2^{-j}$. Otherwise the smaller member $d$ lies in $(j,R]$, so $u_d=j$. Its complementary contribution exceeds its minimum by
\[
 \frac{2^{-j}-2^{-d}}{1-2^{-d}}\ge2^{-j-1}.
\]
Either gain contradicts the assumed bound after subtracting $2T_R$. Thus approaching the boundary forces arbitrarily long initial tuples of the shape used in the construction.

For example, at $n=668\,745\,000$ the first 72 terms and the tail bound
$\sum_{j>72}2^{-j}(n+j)=(n+74)2^{-72}$ give
\[
 0.72024213<C_4(n)<0.72024214<A_4+1/16<3/4.
\]
Thus $H=2$ applies. It forces the primes $668\,745\,001$ and $334\,372\,501$. Direct division also verifies that $j\mid n$ and $1+n/j$ is prime for $1\le j\le7$. The example and the tail estimate are checked in \texttt{certificate\_check.py}.

For $12\mid n$ large, $C_4(n)<3/4$ forces $n+1$ and $(n+2)/2$ prime. Indeed $(n+2)/2$ already counts at the second offset. If $n+1$ is composite the first two offsets contribute at least $1/2+1/4$. If $q=(n+2)/2$ is composite, its largest proper factor $g$ is at least $\sqrt q>4$ for large $n$. As $q$ is odd, $g,2g,q$ are distinct and all count at the second offset. This is the prime-pair obstruction in \cite{Hong}. For comparison, the prime-pair proposition in \cite{First} forces the same pair $q,(q+1)/2$ by a different condition on the carry recursion, with $q=n+1$ here. No matching lower bound is asserted for arbitrary residue classes.

\subsection*{How often can a selected-divisor test use a bounded number of digits?}
The test in \cite[Theorem 3]{Selected} keeps the selected proper divisors in the first $J$ positions after $y$. Its error bound is
\[
 U_J(y)=\sum_{j>J}2^{-j}\tau(y+j)=2^{-J} W_{+,\tau}(y+J)
 \qquad(\beta=2).
\]
For every sufficiently large fixed $B$ and fixed $J\ge1$, the proportion of endpoints $y\in\calI$ with $U_J(y)\le B2^{-J}$ is
$\exp(-(\tfrac14+o(1))L^2)$ by translating the interval in Theorem~\ref{main}. One may use scale $X+J$ and interval exponent $\delta/2$.

A joint statement follows without translating the interval. For fixed $0<\varepsilon<1$ and all sufficiently large fixed $J$, the proportion of endpoints with
\[
 U_J(y)\le\varepsilon,\qquad \sum_{j=1}^J\tau(y+j)\le B J^{C}
\]
is $\exp(-(\tfrac14+o(1))L^2)$, for suitable fixed $B,C$ independent of $J$. For the upper bound, $W_{+,\tau}(y)\le B J^{C}+\varepsilon$ and Theorem~\ref{main} applies. For the lower bound use the centres of Sections~\ref{lower}--\ref{rest} with only the forward divisor condition. The early-offset estimate there bounds the expectation of $\tau(y+j)$ by a fixed polynomial in $j$ for $j\le\lceil b^2\rceil$. The expected weighted contribution of the later offsets is $o(1)$. Hence for large fixed $J$ the expected $U_J$ is below $\varepsilon/4$, while the expected unweighted sum through $J$ is at most $BJ^C/4$ for suitable $B,C$. Markov's inequality leaves at least half the centres with $U_J\le\varepsilon$ and the stated digit budget.

Thus the cost bound for the test in \cite{Selected} is available at many endpoints, even locally. The estimate does not decide the selected residue at any of them.

\section{The absolute minimum and an eventual lower bound}\label{pointwise}
Write $P_r=\prod_{i=1}^r p_i$ for the product of the first $r$ primes. The unshifted records of $w(m)\omega(m)$ are tabulated in \cite{records}. The shift by one affects the value of the minimum below.

\begin{theorem}\label{floor}
Over positive integers the forward maximum has a unique minimizer. More precisely,
\[
 F_+(1)=9w(P_9-1)=1.3840127410\ldots,\qquad
 F_+(n)\ge9w(P_9-2)>F_+(1)\quad(n\ge2).
\]
For all sufficiently large $n$ one also has
\[
 \min\{F_+(n),F_-(n)\}\ge 7w(30033)=1.5840691531\ldots .
\]
\end{theorem}
\begin{proof}
\emph{A witness for each positive integer.}
Put $R=P_8=9699690$ and $P=P_9=23R=223092870$. At $n=1$ take $j=P-1$. If $2\le n\le P-4$, take $j=P-n$. Then $\omega(n+j)=9$, and on $[4,P-2]$ the minimum of $w$ occurs at $P-2$, since $w$ increases to $\ee^\ee$, decreases thereafter and $w(4)>w(P-2)$.

Suppose $n\ge P-3$. As $j$ runs from $4$ to $22R+3$, the integral quotients $(n+j)/R$ form a sequence of $22$ consecutive integers starting at $24$ or above. If all their prime factors were at most $19$, remove for each prime $p\le19$ one term of greatest $p$-adic valuation, allowing the same term to be chosen more than once. At least $14$ terms remain. For every power $p^a$ at most $\lfloor21/p^a\rfloor$ remaining terms are multiples of it, since one was removed whenever such a multiple occurred. Their product therefore divides $21!$, whereas it is at least $24\cdot25\cdots37>21!$. Hence some quotient has a prime factor outside $R$. This gives $\omega(n+j)\ge9$ with $4\le j\le22R+3<P-2$.

\emph{An upper bound at one.}
If $r=\omega(1+j)\le3$, then $rw(j)\le3/\ee$. For $r\ge4$, $j\ge P_r-1>\ee^\ee$, so $rw(j)\le r w(P_r-1)$. For $r\ge128$ we have $p_i\ge3i-5$ for $i\ge3$ by counting integers coprime to $6$. Thus $P_r\ge6\cdot3^{r-2}(r-2)!$ and $P_r-1\ge3^{r-1}(r-2)!$. Integration of $\log x$ gives
\begin{align*}
 \log(P_r-1)&\ge(r-1)\log3+(r-2)(\log(r-2)-1)\\
 &\ge r\log r+(\log3-1)r-2\log r-\log3\ge r\log r .
\end{align*}
Here $\int_{r-2}^r\log x\,dx\le 2\log r$. The last surplus is positive at $128$ and increasing. Hence $rw(P_r-1)\le 1+\log\log r/\log r<1.33$. For the remaining indices other than $9$ we give strict upper bounds.
\[
\begin{array}{c|rrrrrr}
r&4\text{--}7&8&10\text{--}15&16\text{--}31&32\text{--}63&64\text{--}127\\ \hline
r w(P_r-1) < &1.372&1.382&1.381&1.356&1.305&1.257
\end{array}
\]
For reproducibility, reduce each logarithm argument by a power of two to $1\le x\le2$. With $z'=(x-1)/(x+1)$, use the first $40$ terms of $2\sum_{i\ge0}(z')^{2i+1}/(2i+1)$. The error is at most $2(z')^{81}/(81(1-(z')^2))$. The file \texttt{minimum\_check.py} uses integer interval arithmetic for both logarithms, including $\log 2$, and certifies the comparisons. This proves equality and uniqueness.

\emph{The eventual bound.}
Fix a sign $\sigma$ and $n>30033$. Take the unique $i\in[5,2314]$ and $k\in[4,30033]$ with $2310\mid n+\sigma i$ and $30030\mid n+\sigma k$. Put $c=7w(30033)$. Since $6\min(w(5),w(2314))>c$ and $7w(4)>c$, the inequality $F_\sigma(n)<c$ forces all prime factors of $n+\sigma i$ to be at most $11$, and all those of $n+\sigma k$ to be at most $13$. In particular $i\ne k$.

Write $a<a'$ for these two integers. Their difference $d$ is a positive multiple of $2310$ with $d/2310\le12$. Thus $a/a'$ and $d/a'$ are positive rational numbers supported on the primes up to $13$, and their sum is one. The $S$-unit theorem \cite{units} gives only finitely many such pairs. For each of the finitely many choices of $i,k,\sigma$ the difference is fixed, so the ratios determine $a'$ and hence $n$. This proves the asserted bound for both signs.
\end{proof}

\begin{corollary}[Last exceptions, computer-assisted]\label{last}
Let $c=7w(30033)$. The inequality $F_+(n)\ge c$ holds for every $n\ge36707$, and $F_-(n)\ge c$ holds for every $n\ge51057$. Each starting point is sharp.
\end{corollary}
\begin{proof}
We first make the finite reduction exhaustive. An integer is $y$-smooth if all its prime factors are at most $y$. For $n>30033$ take $i,k$ as in Theorem~\ref{floor}. At an exception the integers
\[
 u=(n+\sigma i)/2310,\qquad v=(n+\sigma k)/2310
\]
are respectively $11$-smooth and $13$-smooth, with $13\mid v$ and $1\le d=|u-v|\le12$. In particular $d$ is $13$-smooth. Divide the identity $\min(u,v)+d=\max(u,v)$ by $\gcd(u,v)$ and sort the addends. The resulting triple belongs to
\[
 \mathcal T=\{(A,B,D):1\le A\le B,\ A+B=D,\ (A,B)=1,\ ABD\text{ is }13\text{-smooth}\}.
\]
By von K\"anel and Matschke \cite[Theorem A, $n=6$]{vKM}, $|\mathcal T|=545$. Indeed, in each symmetry class of the $S$-unit equation one takes the positive solution $A/D+B/D=1$ with $A/D\le1/2$ in lowest terms. The authors credit this case to de Weger \cite[p.~7, following Theorem~A]{vKM}. Enumerating the $13$-smooth integers up to $2\,000\,000$ and testing sums already produces $545$ distinct triples. The cited count proves completeness without an assumed search bound.

For each triple choose $x\in\{A,B\}$ and a multiple $d$ of $x$ in $[1,12]$. The unordered pair is $\{(D-x)d/x,Dd/x\}$. Retain pairs with exactly one entry divisible by $13$, assigning that entry to $v$. This gives $507$ distinct ordered pairs. For each sign and each $5\le i\le2314$ retain
\[
 n=2310u-\sigma i>30033\quad\text{if}\quad
 4\le k=i+\sigma\,2310(v-u)\le30033.
\]
Include all smaller centres down to $1$ for the forward sign and $4$ for the backward sign.

Delete a centre if any row below gives an integer $j$ in its interval with $n+\sigma j>0$ and $\omega(n+\sigma j)\ge r$.
\[
\begin{array}{c|ccc}
 r&5&6&7\\ \hline
 \{j\ge3:rw(j)\ge c\}&[6,183]&[5,2349]&[4,30033]
\end{array}
\]
Unimodality and the logarithm bounds give the endpoints. The script \texttt{explicit\_check.py} sieves the shifted integers, counting each prime once. It gives
\[
\begin{array}{c|r|r|r}
 \sigma&\text{candidates above }30033&\text{survivors in total}&\text{last survivor}\\ \hline
 +&612126&5526&36706\\
 -&531291&5755&51056
\end{array}
\]
A second sieve checks all centres through $51056$ directly by marking the intervals that each shifted integer excludes.

Every survivor is a genuine exception. Indeed, for $r\le4$ one has $rw(j)\le4/\ee<c$. For $5\le r\le7$ the table exhausts the shifts reaching $c$, and the other scores are uniformly below $c$ since $w(j)\to0$. If $r\ge8$, then $n+\sigma j\ge P_r>2n$ at a survivor. Hence $\sigma=+1$ and $j>P_r/2$. The same interval calculation gives $rw(P_r/2)<1.43$ for $8\le r<128$. For $r\ge128$ the proof of Theorem~\ref{floor} gives $rw(P_r/2)<1.33$ since $P_r/2\ge3^{r-1}(r-2)!$. These strict bounds also control the supremum.
\end{proof}

\section{The lower tail beyond polynomially many shifts}\label{extended}

The preceding proof used a positive margin at each of a relatively small number of shifts. We now allow exponentially many shifts in a power of $L$. Imposing an exact count at every shift would lose too much. Instead we bound all the counts from above by independent Poisson variables, paying for a whole lower tail at each shift.

\begin{theorem}[Extended lower tail]\label{longtail}
Let $m\ge L$ be real, $s_0=\log m=o(\sqrt L)$, and let $S$ be a nonempty subset of $\{+1,-1\}$. Uniformly over the intervals $\calI$,
\[
 -\log\Prob_\calI\{F_\sigma(n)\le Lw(m)\ \text{for every }\sigma\in S\}
 \sim |S|L\Lambda(w(m))\sim |S|\frac{Lm}{s_0^2}.
\]
\end{theorem}

\begin{proof}
Write $s_0=l$ and $\rho=\delta/20$. Choose a large fixed $D>2$ depending only on $\rho$, and set
\[
 M=\lceil m^D\rceil,\quad P=10M,\quad Y=X^{1/M^6},\quad
 H=\{\sigma j:\sigma\in S,\ 3\le j\le M\}.
\]
Let $N_h$ count primes $P<p\le Y$ dividing $n+h$. We have $M=X^{o(1)}$, $\log M=O_D(l)=o(\sqrt L)$, $P<Y$, and
\[
 \mu=\sum_{P<p\le Y}1/p=L-O_D(l).
\]
Lemma~\ref{generaltransfer} with at most $2M$ offsets and $R=\lceil M^3\rceil$ gives total variation error at most $\exp(-M^3)$, also on progressions of length at least $X^{\delta/2}$ with step coprime to the primes used. Indeed $ML/R=o(1)$ and $R\log(40MY^2)=o(\log X)$. The bound persists on deleting primes.

\emph{Upper estimate for the probability.}
Write $u_h=\min(1,w(m)/w(j))$ for $h=\sigma j$. In the model each prime can hit at most one offset. As in the proof of Proposition~\ref{chernoff}, $\E\prod_h u_h^{N_h}=\prod_{P<p\le Y}(1-\sum_h(1-u_h)/p)\le\exp(-\mu\sum_h(1-u_h))$. On the event being estimated the product is at least $\prod_h u_h^{Lu_h}$. The log probability of the required caps on the $N_h$ is at most
\[
 -L\sum_h I(u_h)+(L-\mu)\sum_h(1-u_h).
\]
Only the factors with $u_h<1$ are tested. The first sum is $|S|\Lambda(w(m))$. Bounding the first $\sqrt m$ terms trivially and applying \eqref{vbound} to the rest, we obtain $\sum_h(1-u_h)=O(m/l)$, since $\sum_{j\le m}\log(m/j)=O(m)$. The error $O_D(m)$ is $o(Lm/l^2)$. The transfer error is negligible on this scale since $M^3/(Lm/l^2)\to\infty$.

\emph{A lower bound in the model.}
For a fixed large constant $C$ to be chosen, let $\mathcal E$ impose
\[
 N_h\le k_h=\left\lfloor Lw(m)/w(j)-Cl\right\rfloor\qquad(h=\sigma j\in H).
\]
The smallest cap tends to infinity since $Lw(m)=L\log l/l$ and $l^2=o(L)$. Write $q=|H|$. For each prime independently generate a Poisson number of points of mean $-\log(1-q/p)$ and label them independently and uniformly from $H$. Retaining only the first point, if any, gives exactly the residue model at $p$. Before discarding points the label totals are independent Poisson variables of common mean
\[
 q^{-1}\sum_{P<p\le Y}-\log(1-q/p)=\mu+O(q/P)\le L
\]
for large $X$, since $L-\mu\to\infty$. Thus, for $Z$ of Poisson law with mean $L$,
\[
 p_0:=\Prob_{\rm model}(\mathcal E)\ge\prod_{h\in H}\Prob(Z\le k_h).
\]

For an integer $k\ge L/2$, put $a=\min(1,k/L)$. We use
\[
 -\log\Prob(Z\le k)\le LI(a)+O\bigl(1+\log(1+\sqrt L(1-a))\bigr).
\]
Indeed, start at $k'=\min(k,\lfloor L\rfloor)$ and sum the last $1+\lfloor c\sqrt L/(1+\sqrt L(1-a))\rfloor$ masses up to $k'$ for small absolute $c>0$. Their ratios to the mass at $k'$ are bounded below by a positive constant, by multiplying $(k'-i)/L$ and using $\sum_{i<r}(1-(k'-i)/L)=O(1)$ over this range. Stirling's formula now gives the estimate.

For $j\le\sqrt m$ the single mass at $\min(k_h,\lfloor L\rfloor)$ gives cost at most $LI(u_h)+O_C(l\log L)$, by the modulus of continuity of $I$ at zero. The excess is $o(Lm/l^2)$ in total. For $\sqrt m<j\le2m$ the ratios $w(m)/w(j)$ are at least $1/2$ (at $j=\sqrt m$ the ratio is $\log l/(2\log(l/2))$), with enough margin for $k_h\ge L/2$. Put $a_h=\min(1,k_h/L)$. By the bounded second derivative on $[1/2,1]$,
\[
 L(I(a_h)-I(u_h))\ll_C l(1-u_h)+l^2/L.
\]
Summing costs $O_C(m)$. By concavity of the logarithm and $\sum(1-u_h)=O(m/l)$, the additional errors in the Poisson estimate together are
\[
 O_C\bigl(m[1+\log(1+\sqrt L/l)]\bigr)=o(Lm/l^2).
\]
For $2m<j\le M$ put $x=\log(j/m)$. The derivative of $w(m)/w(m\ee^x)$ in $x$ is
$\frac{\log l}{l}\frac{\log(l+x)-1}{\log^2(l+x)}\gg_D1/l$.
Thus $k_h\ge L(1+c_D x/l)$ for some $c_D>0$, since $l^2=o(L)$. The Poisson upper-tail bound gives $-\log\Prob(Z\le k_h)\ll\exp(-c'_D Lx^2/l^2)$, using $x/l=O_D(1)$. Grouping into bins $r\log 2\le x<(r+1)\log 2$, $r\ge1$, gives total cost
$O_D(m\sum_{r\ge1}2^r\exp(-c''_D Lr^2/l^2))=o(m)$.
We obtain $-\log p_0\le |S|L\Lambda(w(m))+o(Lm/l^2)$.

\emph{Returning to all primes and shifts.}
The integer probability of $\mathcal E$ is $(1+o(1))p_0$. For any integer $h$ and squarefree $d\le X^\rho$, condition on $d\mid n+h$ and drop the tested primes dividing $d$. Restoring them in their empty states and using the transfer bound on this progression gives
\[
 \Prob_\calI(\{d\mid n+h\}\mid \mathcal E)
 \le \frac{3}{d}\prod_{\substack{p\mid d\\P<p\le Y}}(1-q/p)^{-1}.
\]
Here the left side denotes the conditional probability of divisibility given $\mathcal E$. The extra factors change any reciprocal prime sum by $O(1)$ since $q\sum_{p>P}p^{-2}=O(1)$. Consequently, for any prime range up to $3X$ of reciprocal mass $V$, the conditional chance of at least $u$ factors of $n+h$ there is at most
\[
 3\left(\frac{\ee(V+O(1))}{r}\right)^r,\qquad
 r=\lfloor\rho u/3\rfloor\ge1,\quad 0<n+h\le3X.
\]
Indeed the $r$ smallest factors have product at most $(3X)^{r/u}\le X^\rho$. The estimate concerns positive values only.

For $j\le M$ the primes outside $(P,Y]$ have mass $O_D(l)$ up to $3X$. Taking $u=\lfloor Cl\rfloor$ with $C$ sufficiently large in terms of $D,\rho$ gives probability $o(1/M)$ per shift. This restores the omitted factors within the margin of each cap. For $M<j\le X/2$ write $t=\log j$ and take $u=\lceil Lw(m)t/\log t\rceil$. Now $r\ge\rho L(\log l)t/(4l\log t)$ for large $X$. For $t\ge Dl$,
\[
 \frac{t}{l}\frac{\log l}{\log t}\ge\sqrt{t/l},
\]
since $\log t\ge\log l$ and $\sqrt t/\log t$ increases for $t>\ee^2$. Choose $D$ so large that $\log(r/(\ee(L+O(1))))\ge\tfrac14\log(t/l)$. The product of this lower bound and $r$ exceeds $4t$ eventually, since $L/l\to\infty$ and $(\log l)\log(t/l)/\log t$ is bounded below. These probabilities are summable with tail $o(1)$. For $j>X/2$ the elementary bound used in Theorem~\ref{minthm} suffices. This proves the lower estimate and completes the proof.
\end{proof}

\begin{corollary}[Cost of a second direction]\label{difference}
If $s/b\to\infty$ and $s=o(\sqrt L)$, write $q_1$ for either one-sign quantile and $q_2$ for the quantile of the larger maximum at the same rank. Then
\[
 q_2(s)-q_1(s)\sim(\log 2)\frac{L\log s}{s^2}.
\]
More generally put $a_s=L\log s/s^2$. For any fixed real $x_+,x_-$,
\[
 -\ee^{-s}\log\Prob_\calI\{F_+\le q_1(s)+x_+a_s,\ F_-\le q_1(s)+x_-a_s\}
 \longrightarrow \ee^{-x_+}+\ee^{-x_-}.
\]
Thus the curve $\ee^{-x_+}+\ee^{-x_-}=1$ describes the trade-off at the original rank on the logarithmic probability scale.
\end{corollary}
\begin{proof}
We first record the minor adjustment needed for unequal thresholds. If $\log m_\sigma=l+O(1)$ with $l/\log L\to\infty$ and $l=o(\sqrt L)$, the proof of Theorem~\ref{longtail} gives the negative log probability for levels $Lw(m_\sigma)$ as
\[
 (1+o(1))L\sum_\sigma m_\sigma/(\log m_\sigma)^2 .
\]
Indeed use $m=\max m_\sigma$ for the common prime range and margin, but use $m_\sigma$ in the caps and the splits at $\sqrt{m_\sigma},2m_\sigma$. Each cost estimate is unchanged for that sign since $\log M/\log m_\sigma\le 2D$ eventually and $l^2=o(L)$. Beyond $M$ the common smaller level $Lw(m)$ suffices.

For $d=1,2$ put $l_d=s-b+2\log s-\log d$. For each fixed $\eta>0$, apply Theorem~\ref{longtail} at $m=\exp(l_d\pm\eta)$. The negative log probabilities are $(\ee^{\pm\eta}+o(1))\ee^s$. They straddle the rank since $|\calI|\exp(-\ee^s)\to\infty$. Monotonicity and then $\eta\downarrow0$ give $q_d(s)=L(\log z_d)/z_d$ for some $z_d=l_d+o(1)$. Now $l_1-l_2=\log2$ and $l_d\sim s$. The derivative of $L(\log z)/z$ is $-(1+o(1))a_s$ uniformly for $z=l_1+O(1)$. This proves the difference formula. It also gives $q_1(s)+x_\sigma a_s=Lw(m_\sigma)$ with $\log m_\sigma=l_1-x_\sigma+o(1)$. Substitution in the unequal-threshold estimate proves the second assertion.
\end{proof}

\section{A sharp quantile with a growing prime cutoff}\label{stage}

Here we keep all primes up to a cutoff, even those smaller than the shift. Write $B=\log X$. In this section $a,\lambda$ are fixed,
\[
 0<a<1,\qquad 0<\lambda\le1-a,\qquad Y_\lambda=\exp(B^\lambda).
\]
Replace $\omega$ by the number of distinct prime factors up to $Y_\lambda$ in either maximum or the larger of the two. Denote the resulting lower quantile at fraction $\exp(-B^a)$ by $q_\lambda$, and its unrestricted counterpart by $q$. Thus $q=q_G(aL)$ in the notation of Section~1. We use the same circuit theorem as in \cite{Cutoff}.

\begin{theorem}[Quantile profile and unrestricted bounds]\label{profile}
For $d\ge a$ let $u(d)\ge1$ be defined by $\lambda h(u(d))=d-a$. Set
\[
 C=\frac1{\log(1+a/\lambda)},\qquad d_*=(\lambda+a)/C.
\]
For any sufficiently large fixed $D=D(a,\lambda)$, uniformly in $\calI$ and for all three quantiles,
\begin{align}
 q_\lambda
 &=\max_{a\le d\le D}\frac{\lambda u(d)}d\,(b+\log d)
          +O_{\delta,a,\lambda,D}(b^2/L)\label{prof}\\
 &= C(b+\log d_*)+O_{\delta,a,\lambda}(1/b).\label{profexp}
\end{align}
In particular the leading term and constant term are the same for one direction and both directions. For the unrestricted case put $\lambda=1-a$. Let $r\in(1,\ee)$ solve
\[
 (1-a)(r-1)+\ee a\log r=a.
\]
Then
\begin{equation}\label{newbracket}
 \frac{b+\log(-\log(1-a))}{-\log(1-a)}-O_{\delta,a}(1/b)
 \le q \le \frac{b}{\log r}+O_{\delta,a}(1).
\end{equation}
\end{theorem}

At $a=\lambda=1/2$ the cutoff is $\exp(\sqrt{\log X})$. Its quantile is $(b+\log\log2)/\log2+o(1)$. The coefficient of $b$ in the unrestricted upper bound improves from $4.31107\ldots$ to $3.85977\ldots$. The improvement is strict for every fixed $0<a<1$. We give a direct comparison below.

\subsection*{An extra restriction on the centres}

Write
\[
 K=\lfloor B^a/L^{12}\rfloor,\quad P=\lceil K L^3\rceil,\quad
 W=\lceil B^D\rceil,\quad Z=10W,\quad Q=\prod_{p\le P}p,\quad \rho=\delta/20.
\]
Take $D>2$. The centres of Lemma~\ref{nearcentres} will now use this larger $P$ instead of $10K$. The band proof is unchanged except for the cost of $Q$, now $\exp(O(P))$. We call offsets $1\le |h|\le K$ central. For $K<j\le W$ choose $v_j$ in any fixed compact subinterval of $(1,\infty)$. With $t=\log j$ set
\[
 T_j=\frac{t-\log K+(v_j-1)\lambda L+C_0 b}{\log v_j}
\]
for a sufficiently large fixed $C_0$. We cap the \emph{total} number of prime factors through $Y_\lambda$, including those below the shift.

\begin{lemma}[Weighted centres]\label{refined}
There are weights $0\le f(n)\le1$ on $\calI$ supported on the modified centres above, with
\[
 \sum_{n\in\calI}f(n)\ge|\calI|\exp(-O(P)),\qquad
 \omega_{\le Y_\lambda}(n\pm j)\le T_j\quad(K<j\le W)
\]
on their support. For the normalized measure $\nu$, any offset $h$ and $d\le X^\rho$ supported on primes exceeding $P$,
\begin{equation}\label{newmeasure}
 \Prob_\nu(d\mid n+h)\le\frac{10}d\prod_{p\mid d}D_p,\qquad D_p=(1-C_1 KL/p)^{-1},
\end{equation}
where $C_1$ is fixed. The weights may depend on the $v_j$.
\end{lemma}

\begin{proof}
Split $P<p\le Y_\lambda$ into the middle primes $p\le Z$ and the large primes $p>Z$. Every prime here excludes the $2K$ central hits in Lemma~\ref{nearcentres}: the relevant bands have $2^i\gg B^{1-\lambda}\ge B^a$ and $i=O(L)$, hence $J_i=K$. All arguments on these two ranges will also apply when an arbitrary subset of their primes is deleted. Primes up to $P$ are frozen by $Q\mid n$ and contribute $\omega_{\le P}(j)$ at either sign.

\emph{The model and the weight.}
Use independent residues and condition on no central hits in the two ranges, at probability at least $\exp(-O(KL))$. Each admissible residue at $p$ now has probability $1/(p-2K)$. For $K<|h|=j\le W$ let $m_h$ count the frozen and middle hits, and $N_h$ the large hits. Large primes hit at most one of these offsets. Write $q_0=2(W-K)$ and fix $\mu=\lambda L+C_2$ with $C_2$ so large that
\[
 \sum_{Z<p\le Y_\lambda}\frac{-\log(1-q_0/(p-2K))}{q_0}\le\mu.
\]
This follows from Mertens' estimate and $W\sum_{p>Z}p^{-2}=O(1)$. Thus $(N_h)$ is dominated coordinatewise by independent Poisson variables of mean $\mu$. Indeed, at each prime use independent Poisson counts for the labels with the indicated summand as common mean. Keep only the first point in random order if there are any, and sum over primes. The retained points have the required law. Deletions only decrease the required means.

Given the middle configuration put
\[
 p_h=\Prob\{\operatorname{Pois}(\mu)+m_h>T_j\},\qquad
 S=\sum_h p_h,\qquad g=\prod_h(1-p_h)^4.
\]
Use as weight the indicator of the modified centres, times $g$ and the indicator of all caps $m_h+N_h\le T_j$. The fourth power amounts to requiring four independent extra Poisson trials at each offset to pass. This weight makes configurations with a large sum of failure probabilities inexpensive in the transfer argument.

In the centrally conditioned model the mean of $S$ is $O(K)$, uniformly in deletions. Indeed the middle primes have reciprocal mass $O_{a,D}(1)$, and the moment with base $v_j$ gives
\[
 \E p_h\ll v_j^{\omega(j)}(K/j)\exp(-C_0 b).
\]
Sum in unit log blocks using $\sum_{j\le x}v^{\omega(j)}\ll_v x(\log x)^{v-1}$ with $v=\sup v_j$. Also with probability $1-o(1)$ every $m_h=O_D(L/b)$, with constants allowed to depend on $a$. The frozen contribution satisfies this by the factorial bound. For the middle part use the factorial moment bound $O(1)^s/s!$ at $s=\lceil C_3L/b\rceil$ with $C_3>2D+4$, and sum over the offsets. As $\inf_{v_j}(v_j-1)/\log v_j>1$, this makes every $p_h=o(1)$ by the Poisson exponential moment bound. On a set of probability at least $1/2$ one thus has $S=O(K)$ and $p_h\le1/2$ for all $h$. By the domination, given this configuration the probability of all actual caps is at least $\prod_h(1-p_h)$. The model mass $p_0$ including central avoidance in these ranges and the weight is therefore at least $\exp(-O(KL))$.

\emph{Restoring deleted primes.}
Interpret the four trials as independent extra variables. Under the model conditioned on passing everything in the two ranges, the expected number of offsets where any of the five counts equals $\lfloor T_j\rfloor$ is $O(KL)$. To prove this, discard configurations with $S>C_4KL$ at conditional cost at most $\exp(-4C_4KL)/p_0$ using $g\le\exp(-4S)$. Even multiplied by $5q_0$ this is negligible for large $C_4$. At any remaining middle configuration, before imposing the caps, for any one of the five vectors
\[
 \sum_h\Prob\{\text{count at }h\ge\lfloor T_j\rfloor\mid (m_h)\}
 \le C_5 S.
\]
Indeed the Poisson tail one step earlier is at most $1+\max_j T_j/\mu=O(1)$ times the original tail, and domination applies to the actual vector. For each vector the probability of at least $s$ such offsets is at most $(C_5 S)^s/s!$ by domination by independent variables. Taking $s=\lceil C_6 KL\rceil$ with $C_6$ sufficiently large makes this negligible even after multiplication by $5q_0/p_0$. This proves the expectation bound. A restored uniform prime can spoil a passing configuration only at a central offset or at one of the counted offsets. Its probability of doing so is at most $C_1 KL/p$ by the union bound, also when one residue hits several offsets. Restoring primes successively proves the deletion factor in \eqref{newmeasure}.

\emph{Transferring the middle primes.}
We need the following consequence of Harsha and Srinivasan \cite[Corollary 14]{HS}, also used in \cite[Lemma 12]{Cutoff}. On any progression of length at least $X^{\delta/3}$ with step coprime to the retained middle primes, a bounded-depth Boolean circuit of AND, OR and NOT gates on residue assertions, of size $\exp(L^{O(1)})$, has probability within $\exp(-B^\sigma)$ of the independent model, for any fixed $a<\sigma<1$. AND and OR may have unbounded fan-in.

The finite residue comparison of OpenAI \cite{FiniteLaw} uses the same binary encoding and Fourier correction to exact independence, following Alon, Goldreich and Mansour \cite{AGM}, together with Braverman's theorem. Here the error must remain small after summation over sieve terms. The linear dependence of the independence order on $\log(1/\varepsilon)$ in \cite[Corollary~14]{HS} allows every fixed $\sigma<1$.

For completeness add independent uniform noise in $[0,1)$ to each least nonnegative residue, divide by its prime and retain $\lceil B\rceil$ binary digits. Decoding by multiplication and rounding down costs at most $2Z^2\,2^{-\lceil B\rceil}$ in probability. Each residue test is a binary interval test of bounded depth and polynomial size in $B$ by comparison at the first differing bit. In the model the bits are independent and fair. Fix $\sigma<\sigma'<1$. The cited theorem gives error $\exp(-B^{\sigma'})$ for $r$-wise independent fair bits with $r=B^{\sigma'+o(1)}$, since the required order is a fixed power of the logarithm of circuit size times $B^{\sigma'}$. On the progression each nonconstant product of at most $r$ bit signs has mean of modulus at most $2Z^r X^{-\delta/3}$ by the Chinese remainder theorem. The sum $E$ of the absolute means is $\exp(-\Omega(B))$ since the number of products is at most $(1+Z\lceil B\rceil)^{r+1}$. To correct these means, add to the law a measure with density $E-\sum_\chi(\E\chi)\chi$ with respect to fair bits, summing over those products, and divide by $1+E$. This density is nonnegative and all the indicated means cancel by orthogonality. The total variation cost is at most $E$, proving the consequence.

\emph{Transferring both ranges together.}
Use the Bonferroni sums of orders $m-1,m$, $m=\lceil KL^2\rceil$, on the actual cap failures, retaining $g$ and all central avoidances in every term. Given the middle configuration and central avoidance, domination bounds the sum of $m$-fold intersections by $S^m/m!$. After multiplication by $g$ this is at most $4^{-m}$ since $\exp(4S)\ge (4S)^m/m!$. This bound on the model gap is the purpose of the weight.

We detail the comparison of individual terms on progressions of length at least $X^{\delta/2}$ with step coprime to both ranges. Fix the extra Poisson trials temporarily. A term tests at most $2K+m$ offsets at the large primes. For any fixed configuration of their hits it is a bounded-depth circuit in the middle residues of size $\exp(O(L^2))$: the four extra trials involve all offsets, but each threshold is at most $O(L)$, and one can enumerate all subsets of that many primes to test a count. Constant outcomes need no gates.

Expand in the large-prime support as in Lemma~\ref{generaltransfer}, keeping orders below $R=\lceil KL^5\rceil$. For clarity, a support subset of size $i$ with specified labels has coefficient a signed sum of at most $2^i$ such middle circuits, by evaluating on its subconfigurations. The discarded expectation in either experiment is at most $(1+3^R)$ times the expected binomial coefficient of order $R$ of the large support size. Just as in that lemma this is $\le\exp(-R)$ for large $X$: the model mean bound is $(2K+m)(L+1)$ and $R\log(20(2K+m)Y_\lambda^2)=o(B)$. This remainder estimate is pointwise in the middle input before averaging the support bound.

A specified set of large hits imposes one class modulo the product of those primes. Its intersection with the progression has length at least $X^{\delta/3}$, so the middle estimate applies. Summing its error with the model weights and the $2^i$ factors costs at most
\[
 \exp(-B^\sigma)\sum_{i<R}\frac{(2(2K+m)(L+1))^i}{i!}
 \le \exp(-B^\sigma+O(mL)).
\]
The absolute rounding errors sum to at most $(10(2K+m)Y_\lambda^2)^R X^{-\delta/2}$. These estimates are uniform in the extra trials, so we may average them. There are at most $(2W+1)^{m+1}=\exp(o(R))$ Bonferroni terms. Comparing opposite endpoints proves an absolute error $\exp(-\Omega(KL^2))$ for the entire weighted test, uniformly after deletions.

\emph{The outside bands.}
Multiply the test by the upper and lower band polynomials in Lemma~\ref{nearcentres} for $p>Y_\lambda$ only. To impose $d\mid n+h$, delete all primes dividing $d$ from the test and sieve for the upper bound. Each monomial on the base progression of step $Qd$ is a disjoint union of progressions of step $Qdq'$ with $q'\le X^\rho$, hence length at least $X^{\delta/2}$. The sum of their relative densities with absolute coefficients is at most
\[
 (1+O(L))\prod_{p>Y_\lambda,\,p\ {\rm sieved}}(1+v_p)+o(1)
 \le\exp(O(KL)),
\]
where $v_p=2J_i/p$ as in Lemma~\ref{nearcentres}. This follows by expanding without signs or truncations, with rounding error before normalisation $O(X^{2\rho})$ as there. Thus the preceding absolute error remains negligible even relative to $\exp(-O(KL))$. The model main term factors into the band expectation and the mass of the test. The bounds $0.8V$ and $2V$ of that lemma apply with $V$ the outside product. Removing primes only increases the weight, and the upper ratio incurred in the model is bounded by the deletion factors proved above, together with the smaller $(1-2K/p)^{-1}$ outside. Dividing by the lower count at $d=1$ proves \eqref{newmeasure} and the mass assertion.
\end{proof}

\subsection*{Optimising the profile}
\begin{proof}[Proof of Theorem~\ref{profile}]
Formula \eqref{newmeasure} allows the proof of Lemma~\ref{envelope} on the weighted centres, because $\sum_{p>P}(D_p-1)/p=O(1)$ and the central exclusions are unchanged. Increasing the constants in the summable bounds there, we may exclude a set of $\nu$-mass below $1/4$ to obtain the following estimates for both signs. For $j\le K$ the unrestricted weighted values are at most $\ee b+O(1)$, whereas the values with the cutoff are bounded since all factors counted divide $j$. For $j>W$ the unrestricted values are at most
\[
 \frac{2(1+(v-1)/D)}{\log v}\,b+o(b)+O(1).
\]
Indeed for $DL<t\le L^2$ use $\log t\le2b$ in \eqref{envbound}, and the larger shifts cost $O(1)$. Take the fixed $v$ and then $D$ large enough to make this coefficient smaller than $C/2$. Any fixed positive fraction of the weighted mass gives more integers than the target rank since $P=o(B^a)$.

\emph{Cutoff upper bound.}
For $K<j\le W$ put $d=t/L$. For $d>a$,
\[
 \min_{v>1}\frac{d-a+(v-1)\lambda}{\log v}=\lambda u(d).
\]
Indeed the derivative changes sign at $\lambda h(v)=d-a$. The ratio $\lambda u(d)/d$, parameterised by $u$, has derivative of the sign of $a+\lambda(1-u)$ and a nondegenerate maximum at $u=1+a/\lambda$. This gives $d_*$ and $C$ above. Choose $v_j=u(d)$ away from $a$, using the constant $u(a+\epsilon)$ for $d\le a+\epsilon$. For sufficiently small fixed $\epsilon>0$ this latter region lies strictly below the maximum in leading coefficient, by continuity at $a$ and $d\ge a-O(b/L)$. Rounding $W$ adds only $o(1/L)$ to the endpoint $D$. The bound $T_j w(j)$ from Lemma~\ref{refined} now gives the upper estimate in \eqref{prof}, since $\log K=aL+O(b)$.

\emph{Cutoff lower bound.}
Let $d$ maximise the expression in \eqref{prof}. It tends to $d_*$, by the unique leading maximum on the compact interval, so $u(d)$ stays separated from one. Write $H=\lfloor B^d\rfloor$, $Y'=Y_\lambda^{1/L^{10}}$. Use the one-sign test in the proof of Theorem~\ref{quantiles}(i) on $H\le j\le2H$ with primes $4H<p\le Y'$ and hit threshold
\[
 k=\lfloor\lambda u(d)L-C_3 b\rfloor.
\]
The prime mass is $\mu=\lambda L+O(b)$ independently of $C_3$. With $\Lambda_0$ the model mean number of successes, the same distinct-prime calculation gives
\[
 \log\Lambda_0\ge dL-\mu h(k/\mu)-O(b)
 \ge aL+C_3 b\log u(d)-O(b)-O_{C_3}(b^2/L).
\]
The first-order $O(b)$ is independent of $C_3$, by Taylor expansion using $\partial_k(\mu h(k/\mu))=\log(k/\mu)$ and $\partial_\mu(\mu h(k/\mu))=1-k/\mu$. Fix $C_3$ large enough that $\Lambda_0\ge B^a L^4$. In the thinned Bonferroni argument there take
\[
 z=B^a L/\Lambda_0,\quad m=2\lceil B^a L^2/2\rceil,\quad R=\lceil B^a L^5\rceil.
\]
The model estimate is $\exp(-B^aL)+(B^aL)^m/m!$. For transfer $mL/R=o(1)$ and $R\log(20m(Y')^2)=o(B)$ even if $a+\lambda=1$. The sum of absolute coefficients is $\exp(O(mL))=\exp(o(R))$. Thus the probability of no success is less than $\exp(-B^a)$. A success gives value at least $kw(2H)=\lambda u(d)(b+\log d)/d+O(b^2/L)$, which proves \eqref{prof}. Since the maximum of the leading coefficient is nondegenerate, differentiating at the interior maximizer gives $d=d_*+O(1/b)$. Taylor expansion gives \eqref{profexp}. For $\lambda=1-a$ monotonicity now supplies the lower bound of \eqref{newbracket}.

\emph{Unrestricted upper bound.}
Take $\lambda=1-a$ and $v_j=r$ in the weighted construction. For $K<j\le W$ let $N$ count factors in $(P,Y_\lambda]$ and $R'$ those above $Y_\lambda$ for the shift under consideration. The moment argument of Lemma~\ref{envelope} gives
\[
 \E_\nu[\mathbf1_{\rm good} r^N\ee^{R'}]
 \le\exp(((r-1)\lambda+(\ee-1)a)L+O(b)),
\]
with discarded probability at most $\exp(-3t)$ per shift. Indeed truncate the small-prime expansion at $\lceil100(t+L)\rceil$ factors up to $X^{\rho/(2\lceil100(t+L)\rceil)}$, which exceeds $Y_\lambda$. Use weights $r-1$ below $Y_\lambda$ and $\ee-1$ above it. The primes beyond the expansion cutoff have mass $O(b)$ and the same grouping bound applies. As $N\le T_j$, replacing $r^N$ by $\ee^N$ costs at most $\exp((1-\log r)T_j)$. By the definition of $T_j$,
\[
 (1-\log r)T_j+((r-1)\lambda+(\ee-1)a)L
 = T_j-t+\ee aL+O(b).
\]
Hence the probability of more than $T_j+\ee a L+C_4b$ factors including the frozen ones is at most
$\exp(-3t)+\ee^{\omega(j)}\exp(-t-C_4 b+O(b))$.
Summing over unit log blocks as in Lemma~\ref{envelope} gives $o(1)$ for sufficiently large $C_4$. The defining equation of $r$ yields $T_j+\ee aL=t/\log r+O(b)$. Multiplication by $w(j)$ proves the upper bound since $\log t\le b+O_D(1)$ and $1/\log r>\ee$.

Finally $1/\log r$ is the maximum of $(\lambda u+\ee a)/(a+\lambda h(u))$ for $u\ge1$, by differentiation. At $u=r>1$ put $d=a+\lambda h(r)>a$. Convexity gives $h(\lambda r+\ee a)\le d$. The function $h^{-1}(d)/d$ on the branch $h^{-1}\ge1$ is strictly decreasing, since $h(x)-x h'(x)=1-x$. This gives $1/\log r\le h^{-1}(d)/d<u_a/a$.
\end{proof}

\begin{corollary}[Counting the lower tail at triple-logarithmic levels]\label{invert}
Fix $0<\lambda<1$, $C>0$ and $z\in\mathbb R$ with
\[
 a_0=\lambda(\ee^{1/C}-1)<1-\lambda,\qquad d_0=(\lambda+a_0)/C.
\]
Let $p$ be the proportion in $\calI$ for which the maximum with prime cutoff $Y_\lambda$ is at most $Cb+z$. This may concern either sign or both. Then
\[
 \log(-\log p)=a_0 L+
 \frac{(\lambda+a_0)(C\log d_0-z)}{C^2}\frac{L}{b}
 +O(L/b^2).
\]
More precisely, let $\Phi_L(a)$ denote the maximum on the right of \eqref{prof}, with a common sufficiently large $D$. The root $a_L$ near $a_0$ of $\Phi_L(a_L)=Cb+z$ gives $\log(-\log p)=a_L L+O(b)$.
\end{corollary}
\begin{proof}
The proof of \eqref{prof} is uniform on a sufficiently small fixed closed neighbourhood of $a_0$ inside $(0,1-\lambda)$. Indeed $a$ is bounded away from zero, all slack in the transfer estimates is uniform, the optimizing $d$ remains in a compact interval separated from $a$, and the bases $v_j$ and the moment constants can be chosen in common compact ranges. In this region the maximum is interior and unique for large $L$, by strict negative second derivative of the leading profile near its unique maximum. Differentiating in $a$ at the maximizer $d$ gives
\[
 \Phi_L'(a)=-\frac{b+\log d}{d\log u(d)}
  =-\frac{C(a)^2 b}{\lambda+a}+O(1),\qquad C(a)=1/\log(1+a/\lambda).
\]
Thus the root exists and is unique there. At $a_L\pm C_7 b/L$ with $C_7$ sufficiently large the quantiles strictly bracket $Cb+z$, by \eqref{prof}. At the smaller parameter the quantile exceeds $Cb+z$, so the count is strictly below the unrounded rank there. At the larger parameter the count is at least the rounded rank. Hence
\[
 \exp((a_L-C_7b/L)L)<-\log p\le\exp((a_L+C_7b/L)L),
\]
which gives the asserted $O(b)$ bound even with ties. Finally $\Phi_L(a_0)=C(b+\log d_0)+O(1/b)$. The derivative estimate first gives $a_L-a_0=O(1/b)$ and then the expansion by the mean value theorem.
\end{proof}

\section{The Gaussian transition and the cost of a second direction}\label{gaussian}

Corollary~\ref{difference} already gives a divergent unrestricted gap when $b=o(s)$ and $s=o(\sqrt L)$. Here we reach $s=u\sqrt L$ with $u>0$ fixed. Changing $j$ by a constant factor near $m$ now moves its cap by a bounded number of standard deviations. The Gaussian cost gives an additive $o(1)$ formula for the cutoff gap. Restoring the larger primes leaves an uncertainty of $\ee\log s$ on each side of that formula for the unrestricted gap.

Write $\Phi$ for the standard normal distribution function. Fix $u>0$, put
\[
 s=u\sqrt L,\quad m=\exp(s),\quad
 D_L=\sqrt L\,w(m)=\frac{\log s}{u},\quad
 a_L=\frac{1-1/\log s}{u}.
\]
Define
\[
 J(a)=\int_0^\infty-\log\Phi(a\log t)\,dt\quad(a>0).
\]
The integral is positive and finite by the normal tail bounds. The level at parameter $x$ is $U(x)=(\sqrt L+x)D_L$. In this section $F_{\sigma,Y}$ uses all distinct prime factors at most $Y$ and $F_{\sigma,\infty}=F_\sigma$. For a nonempty set $S\subseteq\{-1,1\}$ and bounded real $x_\sigma$, let
\[
 R_Y(\mathbf x)=-\frac1m\log\Prob_\calI
 \{F_{\sigma,Y}\le U(x_\sigma)\text{ for all }\sigma\in S\},\qquad
 J_L(z)=J(a_L)\exp(-z/a_L).
\]

\begin{theorem}[Transition law]\label{normalcost}
Fix $v\ge u$. Take $\log\log Y=L-v\sqrt L-3L^{1/3}$.
For $v>u$ one may also take $\log\log Y=L-v\sqrt L$. Then
\[
 R_Y(\mathbf x)=\sum_{\sigma\in S}J_L(x_\sigma+v)+o(1/b).
\]
For the unrestricted maxima,
\[
 \sum_{\sigma\in S}J_L(x_\sigma+u)-o(1/b)
 \le R_\infty(\mathbf x)\le
 \sum_{\sigma\in S}J_L(x_\sigma+u-\ee u)+o(1/b).
\]
The errors are uniform on compact sets of parameters $\mathbf x$ and over the intervals $\calI$ of Section~1.
\end{theorem}

\begin{corollary}[Quantiles at the transition]\label{normalgap}
Take the quantile at fraction $\exp(-m)$ of the maximum over the signs in $S$, with $d=|S|$. With the cutoff of Theorem~\ref{normalcost} it is
\[
 q_{d,Y}=D_L\bigl(\sqrt L-v+a_L\log(dJ(a_L))\bigr)+o(1).
\]
In particular $q_{2,Y}-q_{1,Y}=(\log2)(\log s-1)/u^2+o(1)$, where either sign may be used for the first quantile. For the unrestricted quantiles,
\[
 \left(\frac{(\log2)(\log s-1)}{u^2}-\ee\log s\right)-o(1)
 \le q_{2,\infty}-q_{1,\infty}
 \le\frac{(\log2)(\log s-1)}{u^2}+\ee\log s+o(1).
\]
Thus for $0<u<\sqrt{(\log2)/\ee}$ the unrestricted gap tends to infinity at this rank. The bounds do not determine its leading constant or settle divergence at the endpoint $u=\sqrt{(\log2)/\ee}$.
\end{corollary}
\begin{proof}
For equal $x_\sigma=x$ the main term of the cutoff rate equals one at $x=-v+a_L\log(dJ(a_L))$. Its derivative there is $-1/a_L$. Moving the level by any fixed positive amount in either direction changes the main term by order $1/b$ since $D_L\asymp b$. This brackets the rank even with ties, as $|\calI|\exp(-m)\to\infty$. For the unrestricted quantiles use $v=u$ and allow an upward displacement of $\ee uD_L=\ee\log s$ for each quantile before subtraction.
\end{proof}

\subsection*{A sum of Poisson costs}
Let
\[
 W=\lceil m\exp(L^{1/3})\rceil,\quad Z=10W,\qquad
 K_j=\frac{U(x)}{w(j)} .
\]
For a Poisson variable $N$ of mean $\mu=L-v\sqrt L+O(L^{1/3})$, we claim that
\begin{equation}\label{normalint}
 -\frac1m\sum_{3\le j\le W}\log\Prob(N\le K_j-c_j)
 =J_L(x+v)+o(1/b)
\end{equation}
if $0\le c_j\ll\sqrt L/b$ and
$\sum_{m/b^6\le j\le mb^6}c_j\ll m L^{1/3} b^{10}$. Constants may depend on the fixed parameters. Floors are implicit.

Put $z=\log(j/m)$. In the range $|z|\le6\log b$, differentiation of $t/\log t$ at $t=s$ gives
\[
 \frac{K_j-c_j-\mu}{\sqrt\mu}
 =x+v+a_Lz+O\left(L^{-1/6}+\frac{1+z^2+c_j}{\sqrt L}\right).
\]
The normal approximation is needed here for logarithms of probabilities. Uniformly at standardized arguments $|w|\le C\log b$ the Poisson lower tail is $\Phi(w)(1+O(L^{-1/4}))$. Indeed Stirling's formula gives the normal density times the mesh $1/\sqrt\mu$ with relative error $O((1+b^3)/\sqrt L)$ within $b$ standard deviations. Below $-b$ the Poisson Chernoff and normal bounds give $O(\exp(-b^2/3))$, negligible relative to $\Phi(-C\log b)$. Summation of the density differs from its integral by at most a mesh times its maximum on the range of summation, giving relative error $O((1+|w|)/\sqrt L)$ by the normal tail bounds. Since $(\log\Phi)'(w)\ll1+|w|$, the total error divided by $m$ is $o(1/b)$ by the sum condition on $c_j$.

For $j\le\sqrt m$ each cost is at most $\mu$, since the smallest $K_j$ is $\gg\sqrt L\log s$. For $\sqrt m<j<m/b^6$ the thresholds are at least $\mu/3$ and the costs are $O(1+z^2+b)$ by Stirling at the smaller of the threshold and the mean, using $|K_j-L|\ll\sqrt L(1+|z|)$. The total from these ranges is $o(m/b)$. For $mb^6<j\le W$ the derivative of $t/\log t$ gives $K_j-c_j\ge\mu+c\sqrt L\,z$ with fixed $c>0$. Chernoff bounds give cost $O(\exp(-c' z^2))$ since $z\le L^{1/3}+o(1)$. Summing over unit intervals in $z$ costs $o(m/b)$. The corresponding integral tails are negligible by the same normal bounds. The central sum is a Riemann sum in $j/m$ of a decreasing function with endpoint value $O(1+(\log b)^2)$, so the error after normalization is $O((1+(\log b)^2)/m)$. Substituting $t\mapsto t\exp((x+v)/a_L)$ gives \eqref{normalint}.

\subsection*{A comparison in both directions}
Test the shifts $h=\sigma j$ for $3\le j\le W$, $\sigma\in S$, and put $q=|S|(W-2)$. At each prime $Z<p\le Y$ the residues are distinct. Lemma~\ref{generaltransfer} with $R=\lceil WL^3\rceil$ has error at most $\exp(-R)$ even on progressions of length at least $X^{\delta/2}$ coprime in step to the tested primes and after arbitrary prime deletions. Indeed $qL/R=o(1)$ and $R\log(20qY^2)=o(\log X)$ since $v>u$ or the additional $3L^{1/3}$ is present. This extra margin at $v=u$ accommodates the number of shifts in the transfer.

In the independent model the probability of any simultaneous upper caps on these hit counts is between the corresponding products of Poisson lower tails with means
\[
 \mu_-=\sum_{Z<p\le Y}\frac{-\log(1-q/p)}q,\qquad
 \mu_+=\sum_{Z<p\le Y}\frac1{p-q},
\]
respectively, with an extra multiplicative factor $\exp(O(q^2/(Z\log Z)))$ on the upper bound. For the lower bound label independent Poisson points and keep only the first at each prime as in Theorem~\ref{longtail}. For the upper bound use independent counts of mean $1/(p-q)$ per label at $p$ and condition on at most one point at each prime. This gives exactly the residue law. The conditioning costs at most $\exp(O(\sum_{p>Z}q^2/p^2))$. For our purposes we use this upper comparison only for the central shifts $m/b^6\le j\le mb^6$, with $q$ replaced throughout that comparison by their number $q'\ll mb^6$. Then $(q')^2/Z=o(m/b)$. Both means, including with $q'$ in place of $q$, equal $L-v\sqrt L+O(L^{1/3})$ by Mertens' estimate. Ignoring the other shifts and primes and using the central part of \eqref{normalint} proves the lower bound on the rate for the cutoff. Taking $v=u$ also gives the lower bound on the unrestricted rate.

\subsection*{Restoring the other factors}
Set $P=m/L^4$. First impose $n\equiv0$ modulo all primes up to $P$, at logarithmic cost $O(P)=o(m/b)$. Fix also the residues through $Z$. Write $f_{\sigma j}$ for the number of factors so fixed at $n+\sigma j$. We can retain at least half the choices of the latter residues with the following properties simultaneously:
\[
 f_{\sigma j}\ll\frac{\log(2j)}{\log\log(3j)}\quad(j\ge3),\qquad
 \sum_{3\le j\le mb^6} f_{\sigma j}\le m b^{10}.
\]
Here a hit at zero may be counted by its residue. Indeed the contribution through $P$ is at most $\omega(j)$, with sum $O(mb^7)$ by Mertens. The reciprocal mass from $P$ to $Z$ is bounded. Under independent residues the chance of at least $r$ hits there is at most $O(1)^r/r!$. With a sufficiently large constant in the first bound the probabilities sum to less than $1/4$ over all $j$ and signs. Markov gives the second condition outside $o(1)$ of the choices. All classes have asymptotically equal length since the primorial through $Z$ is $X^{o(1)}$.

On each retained class require the counts from $(Z,Y]$ to be at most
\[
 \frac{U(x_\sigma)}{w(j)}-f_{\sigma j}-D,\quad 3\le j\le W.
\]
For the cutoff take $D=0$. For the unrestricted case use $v=u$ and take
$D=\ee u\sqrt L+L^{5/12}$. In the latter calculation replace $x_\sigma$ by $x_\sigma-\ee u$ in \eqref{normalint}. On $|z|\le6\log b$ the difference between $\ee u\sqrt L$ and $\ee uD_L/w(j)$ is $O(1+|z|)$, so the same central calculation applies, with an additional normalized error $O(L^{-1/12}b^6(1+\log b))=o(1/b)$ from $L^{5/12}$. Outside this range a subtraction of $O(\sqrt L)$ leaves all three tail estimates unchanged. The lower comparison and transfer thus give the required lower probability on each class, up to $\exp(o(m/b))$ factors. In particular the model probability of the caps is at least $\exp(-O(m))$.

Condition now on these caps within a retained class. For any integer offset $h$ and squarefree $d\le X^\rho$ supported on primes above $Z$, where $\rho=\delta/20$, the conditional probability of $d\mid n+h$ is at most
\[
 \frac3d\prod_{\substack{p\mid d\\p\le Y}}(1-q/p)^{-1}.
\]
Indeed drop those primes, transfer on the resulting progression and restore their empty states in the model, just as in Theorem~\ref{longtail}. In the exponential moment bound below the replacement of $1/p$ by $1/(p-q)$ on $(Z,Y]$ costs $O(1)$ in any prime sum, since $q\sum_{p>Z}p^{-2}\ll1$.

Here is the exponential bound used to finish. Let $N$ count factors in any prime set above $Z$ of reciprocal mass at most $V$ up to $3X$, at a shift with $0<n+h\le3X$. For $t=\log j\le L^2$ and $1\le r\le\ee$, the argument of Lemma~\ref{envelope} gives
\begin{equation}\label{restoredmoment}
 \Prob(N>z)\le\exp(-5(t+L))+\exp((r-1)V-z\log r+O_\delta(b)).
\end{equation}
Indeed truncate at $R_1=\lceil100(t+L)\rceil$ factors below $X^{\rho/(2R_1)}$. The discarded probability is at most $3(\ee(L+O(1))/R_1)^{R_1}$ by the preceding divisor bound. The remaining larger factors have reciprocal mass $O_\delta(b)$ and the grouping into squarefree products of size at most $X^{\rho/2}$ in that lemma costs only $\exp(O_\delta(b))$ uniformly in $r$.

For $j\le W$ the cutoff case is complete. For the unrestricted case restore the primes above $Y$ through $3X$. Their mass is at most $u\sqrt L+3L^{1/3}+O(1)$. With $r=\ee$ and $z=D$, the second term in \eqref{restoredmoment} is at most
$\exp(-u\sqrt L-L^{5/12}+O(L^{1/3}))=o(1/W)$. Thus all these factors are restored simultaneously outside conditional probability $o(1)$.

For $j>W$ we bound the unrestricted counts in both cases. Let $t=\log j$. For $\log W<t\le 4s$, the cap on the factors above $Z$ is at least $L+c\sqrt L(t-s)$ with a fixed $c>0$, by differentiating $t/\log t$ and using the bound for $f_{\sigma j}$. In \eqref{restoredmoment} take $V=L+O(1)$ and $\log r=c'(t-s)/\sqrt L$ for sufficiently small $c'>0$. The resulting bound is $\ll\exp(-c''(t-s)^2)$ apart from the discarded term. Its sum is $o(1)$ since $(t-s)^2\ge L^{2/3}$ and $4s=O(\sqrt L)$.

For $4s<t\le L^2$ the remaining cap is at least $L(t/s)(\log s/\log t)(1-o(1))$ uniformly, hence at least $3L$ eventually, and its ratio to $t$ tends uniformly to infinity. Use $r=\ee$ in \eqref{restoredmoment} to obtain $O(\exp(-3t))$. For $L^2<t\le\log(X/2)$ it suffices to force fewer than $\lceil C t/\log t\rceil$ factors above $Z$ for a large fixed $C$, since $U(x_\sigma)\to\infty$. With $k=\lceil C t/\log t\rceil$ and $r_0=\lfloor\rho k/3\rfloor$, the $r_0$ smallest such factors have product at most $X^\rho$. Their probability is at most $3(\ee(L+O(1))/r_0)^{r_0}$, which is $O(\exp(-3t))$ for large $C$, as $\log(r_0/(\ee(L+O(1))))\ge(\log t)/3$. Beyond $X/2$ the factorial bound suffices. This proves the lower probability estimates and completes the proof of Theorem~\ref{normalcost}.

\paragraph{A consequence for unrestricted small values.}
For $0<u<\sqrt{(\log2)/\ee}$ and fixed $x$, at most a proportion $\exp(-c m)$ of the centres satisfying $F_+\le U(x)$ also satisfy $F_-\le U(x)$, for some $c=c(u,x)>0$. Indeed subtract the single-sign upper rate from the two-sign lower rate. The difference is at least
$J_L(x+u)(2-\exp(\ee u/a_L))-o(1)$, whose limit is positive. For example, at $u=1/3$ the gap between the unrestricted quantiles is at least $(9\log 2-\ee)\log s-9\log 2-o(1)$, with $9\log 2-\ee>3.52$. Both conclusions use all prime factors.

\section{The remaining question}
Theorem~\ref{floor} gives the eventual lower bound $7w(30033)$. Theorem~\ref{minthm} constructs centres with both maxima at most $\ee\log L+o(1)$. Can bounded values recur infinitely often?

Formally setting $L\Lambda(\theta)=\log X$ in \eqref{second} suggests $\log m(\theta)\sim L$ and $\theta L\sim\log L$, far outside the range $\log m=o(\sqrt L)$ of Theorem~\ref{longtail}. Theorem~\ref{profile} gives a sharp quantile on this scale with a prime cutoff. Its unrestricted bounds for fixed $0<a<1$ still concern ranks containing $|\calI|^{1-o(1)}$ observations. They do not extend to rank one.
 
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}